\documentclass[a4paper,11pt,twoside]{article}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,txfonts,indentfirst}
\usepackage[english]{babel}
\usepackage{microtype,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
linktoc=all,bookmarksnumbered=true,pdfdisplaydoctitle=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Local smoothing for half-waves on closed Riemannian manifolds
in dimensions at least six},pdfauthor={},pdfsubject={Research manuscript for review}}
\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\newcommand{\cB}{\mathcal B}
\newcommand{\cT}{\mathcal T}
\newcommand{\cI}{\mathcal I}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cS}{\mathcal S}

\newcommand{\cM}{\mathcal M}

\newcommand{\cX}{\mathcal X}

\begin{document}
\title{\bfseries\Large Local smoothing for half-waves on closed Riemannian manifolds\\
in dimensions at least six}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{
\endgraf
}
\endgroup
\vspace{-.55cm}
\begin{center}
\begin{minipage}{13cm}
\small\noindent\textbf{Abstract}\quad
We give an argument for the local smoothing estimate for the half-wave on a smooth closed
Riemannian manifold of even dimension $n\ge6$ for $2+8/(3n-2)\le p<\infty$, with an
arbitrarily small positive Sobolev loss. This is the even-dimensional range in the compact
manifold conjecture of Beltran, Hickman and Sogge \cite{BHS}. We use an estimate for packets
meeting two distant balls to control the energy at intermediate radii. At a change of radius
near a submanifold we estimate the largest translated piece and the sum of the energies for
the same choice of translations. Together with the odd-dimensional theorem of Gan, He, Li
and Wu \cite{GHLW}, the argument covers dimensions at least six.
\end{minipage}
\end{center}

\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{Background and motivation}

Let $(M,g)$ be a smooth compact Riemannian manifold without boundary. We take the
Laplace--Beltrami operator $\Delta_g$ to be nonpositive and write
$\mathcal P_g=\sqrt{-\Delta_g}$. For $2\le p<\infty$ the fixed-time estimates
for Fourier integral operators \cite{SSS} give a bound for $e^{it\mathcal P_g}$
from $W^{s_p,p}(M)$ to $L^p(M)$, uniformly on compact time intervals, where
$s_p=(n-1)(1/2-1/p)$ and $n=\dim M$. The question of local smoothing, introduced for the
wave equation by Sogge \cite{Sogge}, concerns the reduction in this loss upon integration
in time.

The examples of Minicozzi and Sogge \cite{MS} show why the range of exponents on a
general manifold differs from the range suggested by focusing at a point in Euclidean
space. A family of geodesics may be concentrated for a whole time interval near a
submanifold. In the compact manifold conjecture of Beltran, Hickman and Sogge
\cite{BHS}, also stated in \cite[Conjecture 1.2]{GHLW}, the predicted gain is any
$\sigma<1/p$ for $p\ge p_n^+$, where
$$
 p_n^+=
 \begin{cases}
  2+8/(3n-3),&n\text{ odd},\\
  2+8/(3n-2),&n\text{ even}.
 \end{cases}
$$
Here and below the time dimension is excluded from $n$.

The cone decoupling theorem of Bourgain and Demeter \cite{BD} and its
variable coefficient counterpart \cite{BHSW} give the gain in the range
$p\ge 2+4/(n-1)$. Gan, He, Li and Wu \cite[Theorem 1.3]{GHLW} obtained the
conjectured range in odd dimensions. Their argument uses an $L^2$ density that
measures packets after changes of angular scale. In even dimensions their lower
threshold is $2+8/(3n-2-\omega(n))$, with
$\omega(n)=4(7n-2)/(3n^2+5n+14)$. Wang \cite[Theorem 2.3]{Wang}
obtained the density estimate from $2+8/(3n-2-4/(n+1))$ and deduced
local smoothing above that number. In particular, the distinction in dimension six
is between $68/27$ and $5/2$.

We use the transverse covering argument of Wang and the density and selection ideas
in \cite{GHLW,Huang}. The treatment of packets near algebraic sets builds on
polynomial partitioning for restriction and oscillatory integrals
\cite{Guth,GHI,Schippa}. The issue for the present problem is to retain the
information in the original density when applying a broad estimate to a smaller
ball. A bound for the sum of the packet energies alone loses information on the
largest contribution on a single such ball.

\subsection{Main results}

Write $J_g=(1-\Delta_g)^{1/2}$ and equip $W^{s,p}(M)$ with the norm
$\|J_g^s f\|_{L^p(M)}$. Time is measured by Lebesgue measure and $M$ by Riemannian
volume.

\begin{theorem}\label{thm:main}
Suppose that $n\ge6$ is even. Let $I\subset\R$ be a compact interval. For
$2+8/(3n-2)\le p<\infty$ and $\varepsilon>0$ one has
\begin{equation}\label{eq:main}
 \|e^{it\mathcal P_g} f\|_{L^p(M\times I)}
 \lesssim_{M,g,I,p,\varepsilon}
 \|f\|_{W^{b_p+\varepsilon,p}(M)},\quad b_p=\frac{n-1}{2}-\frac np.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:all}
For every $n\ge6$, \eqref{eq:main} holds on $I=[1,2]$ for $p_n^+\le p<\infty$
and every $\varepsilon>0$.
\end{corollary}

\begin{proof}
The even case is Theorem~\ref{thm:main}. In odd dimensions apply
\cite[Theorem 1.3]{GHLW} to the wave with initial displacement $f$ and initial
velocity $i\mathcal P_g f$. The velocity norm of order $b_p+\varepsilon-1$ is
bounded by the displacement norm of order $b_p+\varepsilon$, since
$\mathcal P_g J_g^{-1}$ has order zero. Indeed one may first add the smooth
projection onto the kernel to $-\Delta_g$, take the square root by
\cite{Seeley} and subtract the same projection. Use real and imaginary parts if the
data are required to be real. The zero eigenspace contributes a constant in time.
\end{proof}

For completeness, Corollary~\ref{cor:all} also gives the formulation with
two initial data. If $\partial_t^2 u-\Delta_g u=0$ and
$(u,\partial_t u)|_{t=0}=(f_0,f_1)$, then for $s=b_p+\varepsilon$,
$$
 \|u\|_{L^p(M\times[1,2])}\lesssim
 \|f_0\|_{W^{s,p}(M)}+\|f_1\|_{W^{s-1,p}(M)} .
$$
Indeed, complex conjugation gives the estimate for the other sign.
On the orthogonal complement of the zero eigenspace write the solution
as the sum of the two half-waves with data
$(f_0\mp i\mathcal P_g^{-1} f_1)/2$, projecting both data onto this
complement. The inverse there has order $-1$ by the same construction.
On the kernel the solution is the projection of $f_0+t f_1$.

The gain in Theorem~\ref{thm:main} is $1/p-\varepsilon$. For the proof it suffices
to work at $P=p_n^+$. We use
\begin{equation}\label{eq:expo}
\begin{aligned}
 N&=n+1,\quad k=n/2+2,\quad P=2+\frac8{3n-2},\quad
 r=2+\frac8{3n+2},\\
 h&=2+\frac4n,\quad q=2+\frac4{n-1},\quad a_p=p/2-1,\quad
 A_0=(n-1)a_P,\quad \ell=\frac{n^2-n+2}{8(n-2)} .
\end{aligned}
\end{equation}

To explain the role of the dimension, consider a ball of radius $R$ at unit
frequency with density normalized to one. Write $S=R^{1-t}$ for a later radius,
$R^c$ for the product of the degrees used in the cellular steps and $R^{n-B}$
for an upper bound on the energy in one of the final balls. At the first drop in
dimension, the two-ball estimate applies to the original packets. After that
drop each further transverse change of radius from $S_1$ to $S_2$ gives a factor
$(S_2/S_1)^{1/2}$ in the largest energy. Combining these bounds at three
different stages of the same sequence of choices gives, up to small powers,
$$
 B-\frac{c}{a_z}\ \ge\ \frac{n-1/a_z}{2}\,t,\quad z=P,r .
$$
For $z=r$ one coefficient of this convex combination is $(n-6)/(4(n-1))$.
At $n=6$ this coefficient vanishes. The estimate at the first drop in dimension
then has to be retained even in the estimate for a ball of radius $\sqrt R$.

\subsection{Organization}

Section~\ref{sec:geo} describes the normalized phases, the packets and the ball
estimate. Section~\ref{sec:root} treats the terms to which induction on the ball
radius applies. Section~\ref{sec:high} gives the selection in time and the
large-value estimate. Sections~\ref{sec:partition} and \ref{sec:coeff} concern
the broad estimates for data tangent to an algebraic set. Section~\ref{sec:finish}
combines these estimates and passes from frequency-localized waves to \eqref{eq:main}.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item We write $X\lesssim Y$ if $X\le C Y$ with $C$ independent of the large scale
and the ball under consideration, and $X\sim Y$ for the two inequalities.
Constants can depend on the dimension, the fixed coordinate neighborhoods,
finitely many smooth bounds and the chosen small exponents.
\item $\operatorname{RapDec}(S)$ denotes a quantity bounded by $C_M S^{-M}$ for
an arbitrarily large prescribed $M$. The orders of differentiability and the
threshold scale may depend on $M$.
\item The quantity $E$ associated to a list of coefficients is their squared
$\ell^2$ norm. We write $E_*$ for this quantity at the initial scale. All the
norms and angles of vectors and subspaces in a coordinate patch are Euclidean
unless a different bilinear form is specified.
\item Write $z=(x,t)\in\R^n\times\R$, $\xi=(\xi',\xi_n)$ and
$\widehat\omega=(\omega,1)$. The Fourier transform has phase $-x\cdot\xi$.
Fixed Fourier normalization factors are absorbed in amplitudes.
\end{itemize}

\section{Geometric coordinates and packets}\label{sec:geo}

\subsection{Phase functions for the half-wave}

The local coordinates used below have to work at the times of observation.
The output of a wave at a positive time cannot in general be used as new initial
data with an unchanged $L^p$ norm. We describe the choice of the initial
coordinates, including at a singularity of a projection in a previously fixed
coordinate system.

Use first the sign $e^{-it\mathcal P_g}$, and write
$\mathcal H(x,\xi)=|\xi|_{g_x}$ for the Hamiltonian away from the zero section.
Let $(x,\xi)=\chi_t(y,\alpha)$ be its flow. We use the half-wave parametrix and
the local equivalence and composition theorems for Fourier integral operators
\cite{SoggeBook,Hor}. Thus the kernel is associated, modulo a smooth kernel, to
the graph of $\chi_t$ with the additional time covector $-\mathcal H$.
Here one can use the short-time parametrix and compose on a finite subdivision
of any given compact interval. The stationary composition has zero excess since
each canonical transformation is a graph.

\begin{lemma}\label{geo:mixed}
Near any point of the graph over the unit cosphere bundle one can change the
initial position coordinates by a diffeomorphism $y\mapsto Y(y)$ so that the
graph at fixed $t$ is parametrized by the final position $x$ and the new
initial covector $\eta$. The phase $\varphi(x,t,\eta)$ in these coordinates is
positively homogeneous of degree one, and
$$
 \varphi_\eta=Y,\quad \varphi_x=\xi,\quad
 \varphi_t=-\mathcal H(x,\varphi_x),\quad \det\varphi_{x\eta}\ne0.
$$
A finite set of such choices suffices on a compact time interval.
\end{lemma}

\begin{proof}
Write the top row of blocks of $D\chi_t$ as $(A,B)$. Symplecticity gives
$AB^\top=BA^\top$, and the rank of this block row is $n$. Hence
$$
 (A+iB)(A+iB)^*=AA^\top+BB^\top>0 .
$$
The polynomial $\det(A+uB)$ has degree at most $n$ and is nonzero at $i$.
Choose $u$ in $\{0,\ldots,n\}$ at which it is nonzero. Center the original
input coordinates at the given point and let $\alpha_0$ be its covector.
Using the coordinate Euclidean norm, take
$$
 Y(y)=y+\frac{u|y|^2\alpha_0}{2|\alpha_0|^2}.
$$
Its differential at zero is the identity. At fixed $\eta$, the initial covector
in the old coordinates is $D Y(y)^\top\eta$, so the derivative of $x$ in $Y$
at $(0,\alpha_0)$ is $A+uB$. The choice of $Y$ is fixed on the resulting
neighborhood. Homogeneity extends the parametrization along positive rays.

At fixed time the homogeneous canonical transformation preserves the Liouville
form, as follows by contraction of the symplectic form with the generator of
dilations in the fibers. Including the time differential and using
$\xi\cdot\mathcal H_\xi=\mathcal H$, we obtain
$$
 \xi\cdot dx=\eta\cdot dY+\mathcal H\,dt .
$$
Consequently $\varphi=Y(x,t,\eta)\cdot\eta$ has the asserted derivatives. Its
mixed matrix is the transpose of the inverse of the position derivative just
computed. Compactness after restriction to unit covectors proves the last assertion.
\end{proof}

In each chart the phase of the kernel is $\varphi(x,t,\eta)-Y_{\rm in}\cdot\eta$.
Its mixed derivative in $Y_{\rm in},\eta$ is $-I_n$. The graph parametrix in
these coordinates has an amplitude of order zero, which can be taken independent
of $Y_{\rm in}$ after localization modulo a smoothing error. Indeed the difference
$Y_{\rm in}-\varphi_\eta$ in the Taylor expansion of the amplitude is removed
by integration by parts in $\eta$, decreasing the order at each step. For the
positive sign, or after reversing time, we may use
$\varphi_t=\mathcal H(x,\varphi_x)$ throughout the local argument.

\subsection{Coordinates adapted to successive angular changes}

Write $z=(x,t)$ in the original chart and restrict to a positive radial band
and a small slope patch. Fix a large initial frequency $\lambda_0$. For a
point $b$, a central slope $\omega$ and a total angular magnification $D$ set
\begin{equation}\label{geo:map}
\begin{aligned}
 M_{\omega,D}\xi&=(D^{-1}\xi'+\omega\xi_n,\xi_n),&
 F_\omega(z)&=\varphi_\eta(z,\widehat\omega),\\
 X&=\lambda_0 M_{\omega,D}^{\top}(F_\omega(z)-F_\omega(b)),&
 T&=\lambda_D(t-b_t),\quad \lambda_D=\lambda_0/D^2 .
\end{aligned}
\end{equation}
For $Y=(X,T)$ let
$$
 \phi^{\lambda_D}(Y,\xi)=\lambda_0
  [\varphi(z,M_{\omega,D}\xi)-\varphi(b,M_{\omega,D}\xi)].
$$
In a current chart we again use $z$ for its space-time variable and $\lambda$
for its large parameter. The following notation will be used in all charts,
\begin{equation}\label{eq:operator}
\begin{aligned}
 \phi_y(z,\xi)&=\phi^\lambda(z,\xi)-\phi^\lambda(y,\xi),&
 D_{z,y}(\xi)&=\partial_\xi\phi_y(z,\xi),\\
 U_y f(z)&=\int e^{i\phi_y(z,\xi)}f(\xi)\,d\xi,&
 U&=U_0,\quad\Sigma_z(\xi)=\partial_z\phi^\lambda(z,\xi).
\end{aligned}
\end{equation}
The data $f$ are functions of frequency. When changing the center from $y$
to $z_1$ one multiplies them by $e^{i\phi_y(z_1,\xi)}$.

\begin{proposition}\label{prop:geo}
For a fixed sufficiently large initial magnification $D_0$ the following
properties hold uniformly for $D\ge D_0$ on compact subpatches with fixed
margins. The original centers and slopes are taken in slightly larger patches
on which Lemma~\ref{geo:mixed} holds.
\begin{enumerate}
\item For $|\alpha|\ge1$ and $|\xi|\sim1$,
\begin{equation}\label{geo:der}
 |\partial_z^\alpha\partial_\xi^\gamma\phi^\lambda(z,\xi)|
 \le C_{\alpha,\gamma}\lambda^{1-|\alpha|},\quad
 |\partial_\xi^\gamma\phi_y(z,\xi)|\le C_\gamma |z-y|.
\end{equation}
The matrix $\partial_x\partial_\xi\phi^\lambda$ differs from the identity by
$O(D^{-1})$. The spatial gradient $p=\phi^\lambda_x$ is a local frequency
coordinate with uniformly bounded distortion. In that coordinate the time
frequency can be written as $p_n f_z(p'/p_n)$ with $cI\le f_z''\le CI$.
\item The cone of covectors satisfies
$\Sigma_z^\top A_z\Sigma_z=0$, where $A_z$ is real symmetric of signature
$(n,1)$, with $\|A_z\|+\|A_z^{-1}\|\lesssim1$. The normal with time component
one is denoted by $G_z(\xi)=(v_z(\xi),1)$. It is parallel to $A_z\Sigma_z(\xi)$.
Both the spatial velocities and the unit normals are uniformly bi-Lipschitz
functions of slope. For any two slopes $\alpha,\omega$ in the patch,
\begin{equation}\label{geo:convex}
 |\Sigma_z(\widehat\alpha)\cdot G_z(\widehat\omega)|
 \sim |\alpha-\omega|^2.
\end{equation}
The pairing has one sign. The cone and its dual can be mapped to the
standard cones by dual linear changes of uniformly bounded condition number.
\item Applying \eqref{geo:map} in the current coordinates with parameters
$\theta,B$ gives the chart with total magnification $DB$ and original
central slope $\omega+\theta/D$, after centering at the preimage of the
new base point. The absolute Jacobian from the current to the new output
coordinates is comparable to $B^{-(n+1)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For the proof revert to the original notation in \eqref{geo:map}. Write
$u=Y/\lambda_D$, and denote the inverse coordinate map by $Z(u)$. It solves
$$
 F_\omega(Z(u))-F_\omega(b)
   =(u'/D,u_n/D^2-\omega\cdot u'/D),\quad t=b_t+u_t .
$$
The inverse function theorem, with the original chart restricted if necessary,
gives uniform bounds for the required derivatives on $|u|\le c$. Each
differentiation in $u_x$ contributes $O(D^{-1})$. For $\xi=(v,r_1)$ define
$\mathcal H_2(z,\sigma)=\partial_\sigma^2\varphi(z,\widehat\sigma)$.
Taylor's formula and homogeneity give
\begin{equation}\label{geo:tay}
\begin{aligned}
 \lambda_D^{-1}\phi^{\lambda_D}(\lambda_Du,\xi)
 &=u_x\cdot\xi+\frac1{r_1}\int_0^1(1-s)v^\top
  [\mathcal H_2(Z(u),\omega_s)-\mathcal H_2(b,\omega_s)]v\,ds,\\
 \omega_s&=\omega+sv/(Dr_1).
\end{aligned}
\end{equation}
This proves the derivative assertions. For the time derivative keep $F_\omega$
fixed. Implicit differentiation, using the equation for $\varphi_t$, yields
$\partial_{u_t}Z=(-\mathcal H_p,1)$ where $\mathcal H_p$ is evaluated at
$(x,\varphi_x(z,\widehat\omega))$. With $p_0=\varphi_x(z,\widehat\omega)$,
differentiation twice in the angle gives
$$
 C_{ij}:=(\partial_t-\mathcal H_p\cdot\partial_x)(\mathcal H_2)_{ij}
 =(\partial_{\omega_i}p_0)^\top\mathcal H_{pp}\,\partial_{\omega_j}p_0.
$$
In this formula $\mathcal H_p$ is a coefficient of the directional derivative.
The terms involving $\partial^2_{\omega_i\omega_j}p_0$ cancel. The kernel
of $\mathcal H_{pp}$ is the radial line through $p_0$. The vectors
$\partial_{\omega_i}p_0$ together with $p_0$ form a uniformly conditioned
basis by homogeneity and the mixed rank. Thus $C$ is uniformly positive
definite.

Consequently the output gradient in \eqref{geo:tay} is
$(\xi,v^\top C v/(2r_1))+O(D^{-1})$, also after any fixed number of
frequency derivatives. The spatial component is invertible on the patch
with a uniformly smooth inverse. Taking a larger patch first, the graph
over $p$ has the asserted curvature on a convex slope domain containing
the slopes under consideration. If $\sigma=p'/p_n$, then the spatial
velocity in these coordinates is
$$
 (-\nabla f_z(\sigma),-f_z(\sigma)+\sigma\cdot\nabla f_z(\sigma)).
$$
Gradient monotonicity and the quadratic remainder of $f_z$ give the
bi-Lipschitz bounds and \eqref{geo:convex}.

For the quadratic form let $\mathcal L=\operatorname{diag}(g_z^{-1},-1)$ in
the original chart, where $g_z$ denotes the metric at the spatial point.
Write $q_0=\partial_z\varphi(z,\widehat\omega)$,
$q_i=\partial_{\omega_i}q_0$ and $e_t=(0,1)$. Pullback of a covector
$(v,r_1,\tau)$ by \eqref{geo:map} in physical units gives
$$
 \Pi(v,r_1,\tau)=D^{-1}\sum_i v_i q_i+r_1 q_0+D^{-2}\tau e_t .
$$
The matrix of the new form is $D^2\Pi^\top\mathcal L\Pi$. Its entries are
\begin{equation}\label{geo:lor}
 \begin{pmatrix}
 Q & 0 & D^{-1}d_0\\
 0 & 0 & b_0\\
 D^{-1}d_0^\top & b_0 & D^{-2}e_0
 \end{pmatrix},\quad
 Q_{ij}=q_i^\top\mathcal Lq_j=\mathcal H(x,p_0)C_{ij},\quad
 b_0=-\mathcal H(x,p_0).
\end{equation}
Here $d_{0,i}=q_i^\top\mathcal L e_t$ and $e_0=e_t^\top\mathcal L e_t$.
In particular the determinant is $-b_0^2\det Q$, bounded away from zero.
Completing the mixed term in $r_1,\tau$ and diagonalizing $Q$ gives the
stated bounded linear changes. The normal formula follows by differentiating
the quadratic equation. This argument allows the new time frequency to vanish
at the central ray.

Finally $M_{\omega,D}M_{\theta,B}=M_{\omega+\theta/D,DB}$. Differentiating
the phase difference at $\widehat\theta$ gives exactly the spatial coordinate
in \eqref{geo:map} for this product matrix. The time difference is divided
by $B^2$. The absolute Jacobian is $B^{-n-1}$ times the absolute determinant
of the current spatial mixed matrix. This proves the composition assertion.
\end{proof}

\begin{lemma}\label{lem:geometry}
For $|v|\le C_0 S$ and a ball of radius $S\le R$ centered at $y$,
the equation $D_{(x,t),y}(\xi)=v$ defines a time graph $\Gamma(t)=(x(t),t)$
on $|t-y_t|\le 4S$ provided the chart is taken with a sufficiently large
fixed margin. Its velocity is $G_{\Gamma(t)}(\xi)$ and
$|x^{(j)}(t)|\le C_j\lambda^{1-j}$ for $j\ge1$. On that interval the distance
in space to the graph is comparable to the error in this equation.
\end{lemma}

\begin{proof}
The spatial derivative of the left side is within a small constant of the
identity. Its value at $y_x$ is $O(|t-y_t|)$. The equation can therefore
be solved by contraction on a sufficiently large ball of radius $C S$.
Differentiation in time identifies the velocity with the normalized normal
to the frequency surface. Rescaling all spatial and temporal variables by
$\lambda$ and differentiating the implicit equation proves the higher
derivative bounds. The last assertion follows by integrating the spatial
derivative along segments.
\end{proof}

We explain the margins needed here. Start with an interior original base point
and a sufficiently large fixed $D_0$. Require
$R_*\le(\lambda_0/D_0^2)^{1/(1+\epsilon_0)}$ for the first radius.
A time subdivision gives a radius at most half the current one, without
changing $\lambda$. An angular step of factor $K\ge2$ gives exactly
$R/K^2$ and $\lambda/K^2$. Both preserve $\lambda\ge R^{1+\epsilon_0}$
and do not increase $R/\lambda$. In each call use a new center in a fixed
multiple of the old ball. In the original coordinates the sum of the center
displacements is at most
$$
 C(1+\log R_*)R_*D_0^2/\lambda_0=o(1)
$$
as $\lambda_0\longrightarrow\infty$. The total change of the original angular
center is $O(D_0^{-1})$ by the product law. These estimates give the required
margins, first choosing the initial frequency patches with room for this
angular change. Fixed enlargements used internally in a single call obey the
same bounds. All inductions below are over the charts reachable by these
operations. We take $R_*$ bounded separately if the frequency is bounded.

\subsection{Two packet decompositions}

Fix nested compact frequency patches with positive gaps in a larger open chart.
They are described by upper and lower bounds for $\xi_n$ away from zero
and a bounded slope box. Use a smooth multiplier
$\beta(\xi)=\beta_0(\xi_n)\beta_1(\xi'/\xi_n)$ with values in $[0,1]$,
equal to one on an inner patch whose slope projection contains a neighborhood
of zero. The data for the linear estimate are supported in a patch strictly
containing $\supp\beta$. There is a further margin for the windows used below.
We continue to use the multiplier $\beta$ on outputs when a sum of atoms has
slightly larger support than the original data.

A useful consequence of the mixed rank is
\begin{equation}\label{eq:fixedtime}
 \int_{|x-y_x|\le C S}|U_y f(x,t)|^2\,dx\lesssim\|f\|_2^2,
 \quad |t-y_t|\le C S,\quad 1\le S\le R .
\end{equation}
Indeed one may multiply the integrand by a smooth cutoff at scale $S$.
The gradient in $x$ of the phase difference for frequencies $\xi,\xi'$ has
length at least $c|\xi-\xi'|$ by Proposition~\ref{prop:geo}. On the rescaled
unit ball, every positive order derivative is $O_j(S|\xi-\xi'|)$.
Integration by parts in the direction of the gradient, after division by
$S|\xi-\xi'|$ when this is large, bounds the Gram kernel by
$C_M S^n(1+S|\xi-\xi'|)^{-M}$. Schur's test with $M>n$ proves the estimate.

At scale $S$, use either of the following coordinates for the frequency
windows,
$$
 (\sqrt S(\xi'-\omega_\theta\xi_n),\xi_n)
 \quad\text{or}\quad
 \sqrt S(\xi-\xi_\theta).
$$
We call these the thin and isotropic decompositions, respectively. In the first
case $\omega_\theta$ ranges over a slope grid of mesh $S^{-1/2}$ and
$\xi_\theta=\widehat\omega_\theta$. In the second case the centers form a
frequency grid of this mesh in all $n$ coordinates. Write $\omega_\theta$ for
the slope of $\xi_\theta$ also in the second case.

Choose real smooth windows $\psi_\theta$ forming a square partition of unity
on the data patch, with $\sum_\theta\psi_\theta^2\le1$ everywhere. Use translates
of a fixed bump divided by the square root of their sum of squares and an
outer cutoff. The supports have bounded overlap and fixed margins in boxes
$D_\theta$ of bounded size in the indicated coordinates. Window derivatives
in these coordinates are uniformly bounded. In the thin case the radial
interval has fixed length. For bounded $S$ the implicit mesh constants can
be decreased to fit the margins. For $T=(\theta,v_T)$, with $v_T$ in the
Fourier lattice dual to $D_\theta$ including the factor $2\pi$, set
$$
 a_T(\xi)=|D_\theta|^{-1/2}\psi_\theta(\xi)e^{-iv_T\cdot\xi}.
$$
Write $\xi_T=\xi_\theta$, $\omega_T=\omega_\theta$ and
$$
 d_{\omega,S}(v)=(v'/\sqrt S,\widehat\omega\cdot v).
$$
In these last coordinates the thin spatial lattice has bounded mesh
comparable to one in all directions. The isotropic spatial lattice has
mesh comparable to $\sqrt S$ in the original coordinates.

\begin{lemma}\label{lem:atoms}
Analysis by the $a_T$ and synthesis from their coefficients have operator
norm at most one between $L^2$ and $\ell^2$. Synthesis after analysis
is the identity on the data patch. For $|z-y|\le CS$, write
$u=v_T-D_{z,y}(\xi_T)$. For a multiplier $m$ with bounded derivatives
in the window coordinates,
$$
 |U_y(m a_T)(z)|\lesssim_M
  |D_\theta|^{1/2}
  \begin{cases}
     (1+|d_{\omega_T,S}(u)|)^{-M}&\text{in the thin case},\\
     (1+|u|/\sqrt S)^{-M}&\text{in the isotropic case}.
  \end{cases}
$$
\end{lemma}

\begin{proof}
For fixed $\theta$ the Fourier basis on $D_\theta$ gives the analysis
identity with multiplier $\psi_\theta^2$ in the squared norm. Sum over
$\theta$ and take the adjoint. For the pointwise bound subtract the
linear part of $\phi_y(z,\cdot)$ on the central ray. Its remainder in
the thin coordinates is a sum of terms with two transverse factors of size
$S^{-1/2}$, a factor $\xi_n^{-1}$ and integrated angular Hessians.
All required derivatives of the latter are $O(S)$ by \eqref{geo:der}.
In isotropic coordinates ordinary Taylor expansion gives the same derivative
bounds for the remainder. Fourier decay of a smooth function supported in
a fixed box now gives the two conclusions.
\end{proof}

Write $\cA_S$ and $\cS_S$ for analysis and synthesis. For any partial
synthesis $F$ of an earlier frame, even if its support extends beyond the
data patch, we have
$$
 \cS_S\cA_S F=\left(\sum_\theta\psi_\theta^2\right)F,\quad
 \beta\cS_S\cA_S F=\beta F .
$$
For the first isotropic analysis we choose the square partition to be
one on the union of the thin window supports, including their full radial
interval. This is possible by fixing the outer cutoff of the thin frame
strictly inside the larger patch.

In the tree estimates we use the entire isotropic core
$\Gamma_T$ of Lemma~\ref{lem:geometry}. The coarse contact condition at a
$K^2$-ball $B$ with center $(x_B,t_B)$ is
\begin{equation}\label{eq:contact}
 |x_T(t_B)-x_B|\le S^{1/2+d}.
\end{equation}
A fixed enlargement of this inequality is harmless. When
$K\le S^{\delta_*}$ with $\delta_*<1/10$, a packet missing this condition
has a rapidly decreasing contribution on $B$, also after multiplication
by any one of the cap cutoffs of Section~\ref{sec:root}. In the thin
coordinates the radial derivative of a slope cutoff is bounded on an
intersecting window since its slope argument varies there by
$O(S^{-1/2})$ under unit radial differentiation. Use
$K/\sqrt S\lesssim1$ for transverse derivatives. In a list of isotropic
coefficients at center $y$, positions $|v_T|>C_0 S$ may be omitted on
a fixed enlargement of the ball, with error
$\operatorname{RapDec}(S)\|c\|_2$. This follows by Cauchy--Schwarz and
summation of the squared bounds in Lemma~\ref{lem:atoms}, choosing $C_0$
larger than the constant in $|D_{z,y}|\lesssim S$.

\subsection{Transfer of packet coefficients}

\begin{lemma}\label{lem:transfer}
Suppose a finite list of packets at center $y$ and scale $S$ is synthesized,
multiplied by $e^{i\phi_y(y',\cdot)}$ and analyzed at scale $\rho$, where
$|y-y'|\le C S$ and $S^{3/4}\le\rho\le S$. For an isotropic parent and
isotropic child the matrix entry from $T$ to $T'$ vanishes unless the
frequency windows intersect. Its absolute value is bounded by
\begin{equation}\label{geo:cross}
 C_M(\rho/S)^{n/4}
 \left(1+\frac{|v_T-v_{T'}-D_{y',y}(\xi_T)|}{\sqrt S}\right)^{-M}.
\end{equation}
For the change from a thin to an isotropic decomposition at the same scale
one has the same conclusion with prefactor $C_M S^{-1/4}$.
In both cases removing entries at distance greater than $S^{1/2+d}$
in the numerator has operator norm cost $\operatorname{RapDec}(S)$
if the number of parent indices is polynomial in $S$.
\end{lemma}

\begin{proof}
The integral for the matrix entry has phase
$\phi_y(y',\xi)-(v_T-v_{T'})\cdot\xi$. Use the finer window
of width $S^{-1/2}$ in all variables. For two isotropic windows this
is the parent window. Its volume divided by the geometric mean of the
volumes is $(\rho/S)^{n/4}$. In the change from thin to isotropic use
the isotropic window, now the child, giving $S^{-1/4}$. Although its
radial center may differ from that of the thin window by a fixed amount,
the gradient is homogeneous of degree zero. Its variation from the
indicated central value is $O(\sqrt S)$ on the overlap. All derivatives
of order at least two of the phase after normalization are bounded.
Integration by parts proves \eqref{geo:cross}. For fixed $T$ there are
boundedly many child frequency windows in the first case and $O(\sqrt S)$
in the second. Spatial sums outside the stated cutoff decay faster than any
prescribed power by the lattice spacing. Sum the squares over parents
and take the Hilbert--Schmidt bound.
\end{proof}

\subsection{The ball estimate}

For the thin frame at scale $R$ centered at zero let
$c_T=\langle f,a_T\rangle$ and $e_T=|c_T|^2$. Define
\begin{equation}\label{eq:density}
 W_R(f)^2=
 \sup_{\alpha,v,s}
 \frac{1}{R^n s^{n+1}}
 \sum_{\substack{|\omega_T-\alpha|\le s\\
                 |(v_T-v)'|\le Rs\\
                 |\widehat\alpha\cdot(v_T-v)|\le Rs^2}} e_T,
 \quad R^{-1/2}\le s\le1 .
\end{equation}
The supremum allows all translates and all slope centers. Constant enlargements
of each test cost a constant, by covering the enlarged cap first and then
covering the position box. Changing the slope center by $O(s)$ changes the
short coordinate of a difference vector by at most $O(Rs^2)$ on this box.
The smallest test gives $|c_T|\le R^{(n-1)/4}W_R(f)$. The unit aperture
test controls the sum of the energies for $|v_T|\le C_0 R$.

\begin{theorem}\label{thm:ball}
For even $n\ge6$, $\epsilon,\epsilon_0>0$ and $1\le R\le\lambda^{1/(1+\epsilon_0)}$
in the reachable charts of Proposition~\ref{prop:geo}, one has
\begin{equation}\label{eq:ball}
 \int_{B_R(0)} |U(\beta f)|^P
    \lesssim_{\epsilon,\epsilon_0}R^{A_0+P\epsilon}
                    \|f\|_2^2 W_R(f)^{P-2}.
\end{equation}
Here $f$ is an $L^2$ frequency function supported on the data patch.
The constant is uniform in the initial frequency and in all the indicated
changes of center and scale.
\end{theorem}

We prove this theorem in Section~\ref{sec:finish}. The assertion is homogeneous,
so we can take $W_R(f)=1$ when $f\ne0$. In general choose $B_0=100N$ and keep
the active indices
\begin{equation}\label{eq:active}
 \cT=\{T: |v_T|\le C_0 R,\ |c_T|\ge R^{-B_0}W_R(f)\},
 \quad E_*=\sum_{T\in\cT}e_T
 \lesssim \min(\|f\|_2^2,R^n W_R(f)^2).
\end{equation}
There are $O(R^n)$ indices in this position range, by counting the angular
grid and the spatial lattice. The omitted small coefficients cost at most
$O(R^{n-B_0}W_R(f))$ pointwise. For the remote positions use
Lemma~\ref{lem:atoms}, the single coefficient bound and summation in dyadic
annuli $|v_T|\sim 2^j C_0 R$. The normalized discrepancy there is at least
$c 2^j\sqrt R$, and the number of terms is $O(2^{jn} R^n)$.
Their cost is $\operatorname{RapDec}(R)W_R(f)$. These two errors are
discarded only at the beginning of the linear estimate. For bounded $R$ the
same summation and $W_R(f)\le\|f\|_2$ prove \eqref{eq:ball} with a constant
depending on the bound for $R$.

\section{Density under rescaling and the narrow estimate}\label{sec:root}

Fix $R$ large and $\lambda\ge R^{1+\epsilon_0}$. In this section we assume that
\begin{equation}\label{eq:inductive}
 \int_{B_S}|U(\beta g)|^P
 \le C_{\rm lin} S^{A_0+P\epsilon}\|g\|_2^2 W_S(g)^{P-2}
\end{equation}
for $1\le S\le R/2$, in every chart of Proposition~\ref{prop:geo}
with parameter at least $S^{1+\epsilon_0}$. The ball is centered at the
origin in the chart in which $g$ is given. We take $C_{\rm lin}\ge1$.
The estimates below give the terms involving $C_{\rm lin}$ in the proof
of \eqref{eq:ball}. We will estimate the broad term separately.

Set $W=W_R(f)$ and for a subset $\cI$ of the active labels in
\eqref{eq:active} write
$$
 f_{\cI}=\sum_{T\in\cI}c_Ta_T,\quad e(\cI)=\sum_{T\in\cI}e_T .
$$
Thus $\|f_{\cI}\|_2^2\le e(\cI)\le E_*\lesssim R^nW^2$.
We use a fixed smooth cutoff $0\le\chi\le1$ equal to one on
$\supp\beta$ and supported in the interior of the frequency region
on which the frame in Lemma~\ref{lem:atoms} gives exact reconstruction.
All constants in this section are uniform over the charts and the
sets of labels. They may depend on the fixed cutoffs, the bounds in
Proposition~\ref{prop:geo} and the indicated small exponents.

\subsection{Changing the center and the frequency scale}

Let $K=R^\kappa$, $0<\kappa<1/1000$. Choose a smooth nonnegative
partition $\sum_\tau m_\tau=1$ on the slope projection of $\supp\beta$,
with support radii at most $c/K$, centers separated by a fixed multiple
of $K^{-1}$ and derivatives of order $j$ bounded by $C_jK^j$.
We also write $m_\tau(\xi)$ for $m_\tau(\xi'/\xi_n)$.
Choose $c$ so that $\beta_1=1$ on $|\omega|\le 2c$, where
$\beta(\xi)=\beta_0(\xi_n)\beta_1(\xi'/\xi_n)$. Include the caps meeting
the boundary of the slope projection. Set
$$
 \cI(\tau)=\{T\in\cI:\supp a_T\cap\supp m_\tau\ne\varnothing\}.
$$
Since $R^{-1/2}\ll K^{-1}$, we have
\begin{equation}\label{pack:neighbors}
 U(\beta m_\tau f_\cI)=U(\beta m_\tau f_{\cI(\tau)}),
 \quad \sum_\tau e(\cI(\tau))\lesssim e(\cI).
\end{equation}
The cap multipliers will be the same at every observation point.

We compare two scales as in \cite[Section 4.4]{Huang} and
\cite[Lemma 4.6]{GHLW}. We give the comparison for the coefficients
in \eqref{eq:density}, including the effect of a cap multiplier on an
arbitrary partial sum. For angular rescaling take $D=K$, $J_0=1$,
let $\omega$ be the center of $\tau$ and set $m=\beta_1 m_\tau$
in slope coordinates. For time subdivision take $D=1$, $\omega=0$,
$m=1$ and $J_0\ge1$. Write
$$
 M\xi=(\xi'/D+\omega\xi_n,\xi_n),\quad R'=R/D^2,\quad S=R'/J_0 .
$$
At a center $z_c$ with $|z_c|\lesssim R$, define
\begin{equation}\label{pack:child}
 \Psi_c(\xi)=\phi^\lambda(z_c,M\xi),\quad
 g_c(\xi)=|\det M|\chi(\xi)m(M\xi)e^{i\Psi_c(\xi)} f_\cI(M\xi).
\end{equation}
The phase in the new integral is $\phi_{z_c}(z,M\xi)$.
In the angular case the identity
$$
 \beta(\xi)\chi(\xi)m(M\xi)=\beta(M\xi)m_\tau(M\xi)
$$
holds on the whole transformed cap, since the last coordinate is
unchanged and the new slope has modulus at most $c$. In the time case
$\beta\chi=\beta$. Thus the same fixed output multiplier $\beta$ works
at the next scale. In particular, derivatives of powers of a radial
cutoff do not enter the induction.

\begin{lemma}\label{lem:inherit}
For $S\ge1$ and any fixed $\delta_0>0$, the data in \eqref{pack:child}
satisfy
\begin{equation}\label{pack:inherit}
 \|g_c\|_2^2\le D^{1-n}e(\cI),\quad
 W_S(g_c)^2\lesssim_{\delta_0} R^{C_n\delta_0}J_0^{n-1}W^2 .
\end{equation}
\end{lemma}

\begin{proof}
The first inequality follows from the synthesis bound and
$|\det M|=D^{1-n}$. Write $\rho_T=D(\omega_T-\omega)$.
In the new frequency variables an old atom has angular width
$O((R')^{-1/2})$ and position $M^\top v_T$. In fact
$$
 (M^\top v)'=v'/D,\quad
 \widehat{\rho_T}\cdot M^\top v=\widehat\omega_T\cdot v .
$$
Here and below $\widehat u=(u,1)$ for a slope $u$.
By homogeneity and Taylor expansion about $\widehat\omega$,
$\Psi_c$ after subtraction of its linear part there in the old
variables has derivatives of all required orders bounded by $C_jR'$.
Indeed the remainder in the new variables contains two factors $D^{-1}$
and the old phase increment has frequency derivatives $O_j(R)$.
In particular, for $|\rho-\alpha|\le h$,
\begin{equation}\label{pack:shear}
 \begin{aligned}
 |\nabla\Psi_c(\widehat\rho)-\nabla\Psi_c(\widehat\alpha)|
       &\lesssim R'h,\\
 |\widehat\alpha\cdot(\nabla\Psi_c(\widehat\rho)
              -\nabla\Psi_c(\widehat\alpha))|&\lesssim R'h^2 .
 \end{aligned}
\end{equation}
The second estimate uses $\Psi_c''(\widehat\alpha)\widehat\alpha=0$.

For a child label $U$ the matrix entry vanishes unless the frequency
windows meet. On intersection $|\rho_T-\omega_U|\lesssim S^{-1/2}$. We use only
columns meeting the cutoff in \eqref{pack:child}, so the slopes $\rho_T$
lie in the enlarged frequency patch.
Apart from entries of size $\operatorname{RapDec}(R)$,
we have
\begin{equation}\label{pack:near}
 b_{TU}=M^\top v_T-v_U-\nabla\Psi_c(\widehat{\rho_T}),\quad
 \frac{|b_{TU}'|}{\sqrt{R'}}+|\widehat{\rho_T}\cdot b_{TU}|
 \le R^{\delta_0}.
\end{equation}
To see this, use coordinates
$\xi=(\rho_T r+u/\sqrt{R'},r)$ on the transformed old window.
After subtraction of the linear term at $\widehat{\rho_T}$ the phase
has bounded derivatives in these coordinates, since the remainder
has two transverse increments of size $O((R')^{-1/2})$.
The transverse argument of the new window is
$$
 \sqrt{S/R'}\,u+\sqrt S(\rho_T-\omega_U)r .
$$
Both coefficients are bounded. In the old slope variable the cap
multiplier is evaluated at $\omega_T+u/(r\sqrt R)$, so its derivatives
in $(u,r)$ are bounded as well. Integration by parts gives
\eqref{pack:near}, including the sign of the translation.

Fix a test of width $s\ge S^{-1/2}$ for $W_S$. Take the union of the
old labels which can satisfy \eqref{pack:near} for some row in this
test with intersecting windows. Their slopes $\rho_T$ lie in an
$O(s)$ neighborhood of the center of the test. Cover it by
$O(J_0^{(n-1)/2})$ cubes of width $h=s/\sqrt{J_0}$. For a cube with
center $\alpha$, translate the test box by $+\nabla\Psi_c(\widehat\alpha)$
and measure the short coordinate relative to $\alpha$. Reorienting
the test contributes at most $O(sSs)$ to the short side. By
\eqref{pack:shear}, \eqref{pack:near} and
$$
 Ss\le R'h,\quad Ss^2=R'h^2,\quad
 \sqrt{R'}\le R'h,\quad 1+h\sqrt{R'}\le2R'h^2,
$$
the associated $M^\top v_T$ occupy a box with transverse and short
sides $O(R^{\delta_0}R'h)$ and $O(R^{\delta_0}R'h^2)$.
Pulling back by $M^\top$ gives $O(R^{C_n\delta_0})$ parent tests of
width $h/D\ge R^{-1/2}$. Their individual volume ratio is
$$
 \frac{R^n(h/D)^{n+1}}{S^n s^{n+1}}
      =D^{n-1}J_0^{(n-1)/2}.
$$
Apply the first inequality of \eqref{pack:inherit} once to this union
of parent columns and the analysis bound once to all the child rows
in the test. The number of cubes, the volume ratio and $D^{1-n}$
give $J_0^{n-1}$. There are polynomially many active columns and
polynomially many rows in a single test, uniformly in its translate.
Thus the discarded entries have total squared contribution bounded by
$\operatorname{RapDec}(R)e(\cI)$ after increasing the number of derivatives.
Use $e(\cI)\lesssim R^nW^2$ and take the supremum over the tests.
\end{proof}

\subsection{Short time intervals}

Let $J=\lceil R^\eta\rceil$ with $0<\eta<1/4$ and divide the time
axis into the intervals $I_i=[iR/J,(i+1)R/J)$, $i\in\Z$. Only $O(J)$ of
them meet $B_R$. We use the following estimate for any choices of
active labels $\cI_i$ on these intervals.

\begin{lemma}\label{lem:short}
Under \eqref{eq:inductive},
\begin{equation}\label{pack:short}
 \begin{aligned}
 \sum_i\int_{B_R\cap\{t\in I_i\}} |U(\beta f_{\cI_i})|^P
 &\lesssim_{\delta_0} C_{\rm lin} R^{A_0+P\epsilon+C_n\delta_0}
     J^{-P\epsilon} W^{P-2}\sum_i e(\cI_i).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
At the midpoint of $I_i$ use a spatial net of mesh comparable to
$R/J$ to cover the strip in $B_R$ by balls of radius $S=2R/J$.
For large $R$ we have $S\le R/2$. At a center $z_c$ retain the
labels satisfying
$$
 |v_T-D_{z_c,0}(\xi_T)|\le C S .
$$
Each label is retained in boundedly many balls of the strip by the
uniform inverse bound in the spatial variables of Proposition~\ref{prop:geo}.
For the other labels, choosing $C$ sufficiently large gives a
discrepancy at least a constant times $S$ throughout the ball.
Since $S/\sqrt R\gtrsim R^{1/4}$, Lemma~\ref{lem:atoms} and
Cauchy--Schwarz bound their total output there by
$\operatorname{RapDec}(R)e(\cI_i)^{1/2}$. The resulting errors can be absorbed
in \eqref{pack:short}, since $e(\cI_i)^{a_P}\lesssim R^{na_P}W^{P-2}$.
Use Lemma~\ref{lem:inherit} with $J_0=J/2$ and apply
\eqref{eq:inductive} on each ball. The parameter is unchanged, and
$$
 S^{A_0+P\epsilon}J_0^{(n-1)a_P}
 =R^{A_0+P\epsilon}J_0^{-P\epsilon}.
$$
Summing the retained energies proves \eqref{pack:short}.
\end{proof}

\subsection{The broad integral}

Take a maximal $K^2/4$-separated set of centers in $B_R$ and use
the complete balls of radius $K^2$ about them. For a ball $B$ with
center $z_B$ and a $(k-1)$-dimensional linear space $V\subset\R^N$, set
$$
 d_B(\tau,V)=\min_{\omega\in\supp m_\tau}
     \dist\left(\frac{G_{z_B}(\widehat\omega)}
     {|G_{z_B}(\widehat\omega)|},V\right).
$$
Here $\supp m_\tau$ is the closed support in slope coordinates.
For a list $\cB$ of complete balls, a nonnegative Borel function
$\Psi$ on $[0,\infty)$ with $\Psi(0)=0$ and a positive integer $A$,
define
\begin{equation}\label{eq:broad}
 \cM_{\Psi,A}^y(g;\cB)=
 \sum_{B\in\cB}\min_{V_1,\ldots,V_A}
 \max_{\substack{\tau:\ d_B(\tau,V_j)>K^{-2}\\1\le j\le A}}
 \int_B \Psi(|U_y(\beta m_\tau g)(z)|)\,dz .
\end{equation}
The cap in the maximum must pass all $A$ tests. The minimum is over
$(k-1)$-planes and the maximum over the empty
set is zero. Only finitely many sets of caps occur, so a minimizing
choice exists. We omit the superscript for $y=0$ and use $p$ in
place of $\Psi$ for $\Psi(v)=v^p$. The cap partitions and the
separation test are unchanged when the data are recentered at $y$.

If $\Psi(v+w)\le C_\Psi(\Psi(v)+\Psi(w))$ for $v,w\ge0$ and $\Psi$ is
increasing, taking the union of the two lists of minimizing spaces
on each ball gives
\begin{equation}\label{pack:broad-sum}
 \cM_{\Psi,A_1+A_2}^y(g_1+g_2;\cB)
 \le C_\Psi\left(\cM_{\Psi,A_1}^y(g_1;\cB)
                 +\cM_{\Psi,A_2}^y(g_2;\cB)\right).
\end{equation}

For any choice of $A$ planes on $B$, denote by $\mathcal N_B$ the
union of the caps with $d_B(\tau,V_j)\le K^{-2}$ for some $j$.
We have
\begin{equation}\label{pack:cap-count}
 \#\mathcal N_B\lesssim_A K^{k-3}.
\end{equation}
We include the count at the boundary of a cap, following the
geometric estimate in \cite[Lemma 5.6]{GHLW}.
Apply the bounded linear change for the cone of normals from
Proposition~\ref{prop:geo} and take the section at last coordinate
one. The directions have the form $(v,1)$, $|v|=1$. If such a direction
lies within $O(K^{-2})$ of the transformed plane, its projection onto the
plane has last coordinate bounded away from zero. Dividing by that
coordinate gives a point within $O(K^{-2})$ of $v$ in an affine
$(k-2)$-plane $w+V'$ in $\R^n$, where $w\perp V'$. Writing the point
as $w+u$, we obtain
$$
 \left||u|^2-(1-|w|^2)\right|\lesssim K^{-2}.
$$
This set is covered by $O(K^{k-3})$ balls of radius $O(K^{-1})$ in
$V'$. Indeed, for $1-|w|^2\lesssim K^{-2}$ a bounded number suffices.
Otherwise the radial thickness is $O(K^{-1})$ and the sphere has
dimension $k-3$ and bounded radius. The slope parametrization on the
patch is uniformly bi-Lipschitz. The covering thus applies to the
points of the caps that satisfy the distance test. Enlarging by the
diameter of a cap and using center separation proves
\eqref{pack:cap-count}.

\subsection{Decoupling on a small ball}

We state the freezing estimate also for the rescaled phases used
in Section~\ref{sec:high}. For $C=B(z_*,H^2)$ write
$$
 w_C(z)=(1+|z-z_*|/H^2)^{-M_0},
$$
where $M_0>N$ is any fixed large number. The sum of these weights
is uniformly bounded for centers separated by a fixed multiple of $H^2$.

\begin{lemma}\label{lem:freeze}
Let the phase be as in Proposition~\ref{prop:geo} with parameter
$\lambda'$. Fix $\omega_0>0$ and suppose that $2\le H\le R$,
$C^+=B(z_*,H^2R^{\omega_0})$ lies in the chart and
$$
 H^4 R^{2\omega_0}/\lambda'\le R^{-\omega_0}.
$$
Let $F_\theta=U_y g_\theta$ for integrable frequency data in the fixed
patch supported on slope balls of radius $O(H^{-1})$ with centers
separated by at least $c'/H$, $c'>0$ fixed. For $2\le p\le q$ and
$\sigma>0$,
\begin{equation}\label{pack:freeze}
 \begin{aligned}
 \int_C\left|\sum_\theta F_\theta\right|^p
 &\lesssim_{\sigma} H^\sigma
       \left(\sum_\theta X_\theta^2\right)^{p/2}
       +\operatorname{RapDec}(R)\left(\sum_\theta\|g_\theta\|_1\right)^p,\\
 X_\theta^p&=\int_{C^+}|F_\theta|^p w_C .
 \end{aligned}
\end{equation}
The constants may also depend on $\omega_0,M_0$ and the constants
in the conditions on the slope balls. No derivatives of $g_\theta$
are required.
\end{lemma}

\begin{proof}
Choose a Schwartz function $\psi$ bounded below in modulus on the
unit ball with Fourier support in a fixed ball. Use the window
$\psi_C(z)=\psi((z-z_*)/H^2)$. For $u=z-z_*$ write the phase as
$$
 \phi_y(z_*,\xi)+u\cdot\Sigma_{z_*}(\xi)+E(u,\xi).
$$
On $C^+$ the error is $O(H^4R^{2\omega_0}/\lambda')$ and
$\partial_u^\alpha E=O_\alpha((\lambda')^{1-|\alpha|})$ for
$|\alpha|\ge2$. The Taylor remainder of order $l$ in the phase
is bounded by
$$
 C_l (H^2R^{\omega_0})^2(\lambda')^{-1}
          (H^2R^{\omega_0}/\lambda')^{l-1}.
$$
For any prescribed $M_1$, expand the phase to sufficiently high
order and then expand the exponential of its nonlinear terms.
This gives a polynomial $P_{M_1}(u,\xi)$ with uniformly bounded coefficients,
of degree depending on $M_1,\omega_0$, such that
$|e^{iE(u,\xi)}-P_{M_1}(u,\xi)|\lesssim R^{-M_1}$ on $C^+$.
Let $G_\theta$ be the function on $\R^N$ obtained from $\psi_C F_\theta$
by this replacement. Outside $C^+$ the $L^p$ norm of $G_\theta$ is
$O(R^{-M_1})\|g_\theta\|_1$ by Schwartz decay, since $H\le R$ and
the degree is fixed. Inside $C^+$ the error in $L^p$ is bounded by
$C R^{-M_1}\|\psi_C\|_p\|g_\theta\|_1$.

The Fourier support of $G_\theta$ lies within $O(H^{-2})$ of
$\Sigma_{z_*}(\supp g_\theta)$. Multiplying by $P_{M_1}$ only differentiates
the Fourier transform of the window. After the bounded linear
normalization of Proposition~\ref{prop:geo}, this is a neighborhood
of a sector of angular width $O(H^{-1})$ on the standard cone in
a fixed compact annulus. Apply the cone decoupling theorem of
Bourgain and Demeter \cite[Theorem 1.2]{BD} in dimension $N=n+1$.
For $2\le p\le 2N/(N-2)=q$ it gives
$$
 \left\|\sum_\theta G_\theta\right\|_{L^p(\R^N)}
 \lesssim_\sigma H^{\sigma/p}
        \left(\sum_\theta\|G_\theta\|_{L^p(\R^N)}^2\right)^{1/2}.
$$
For the comparison with the standard sectors, the angular map and
its inverse have bounded derivatives. Thus each standard sector
meets boundedly many of our enlarged sectors and conversely.
The smooth standard projections have bounded $L^1$ kernel norms.
Indeed, with $r$ the spatial component along the central ray,
$v$ the orthogonal spatial component and $s$ the time frequency,
their symbols are smooth cutoffs at unit scale in
$(r,Hv,H^2(s-r))$. A fixed finite subdivision handles the radial
interval. Young's inequality and the finite overlap give the displayed
estimate for the indicated supports. The Jacobian of the linear
normalization enters both sides equally. Now $|\psi_C|^p\lesssim w_C$ and
$\|\psi_C\|_p^p\lesssim H^{2N}$. Taking $M_1$ sufficiently large
and using the lower bound for $|\psi_C|$ on $C$ proves
\eqref{pack:freeze}.
\end{proof}

\subsection{The linear broad and narrow decomposition}

For each $i$, let $\cB_i$ be a sublist of the complete balls meeting
$I_i$ and let $X_i$ be any measurable subset of
$B_R\cap\{t\in I_i\}$ covered by $\cB_i$. Here a ball meeting more than
one strip is used with the data of the strip in question. Write
$U_{i,\tau}=U(\beta m_\tau f_{\cI_i})$. For each $B\in\cB_i$ choose
minimizing planes in \eqref{eq:broad} for $p=P$ and denote the
associated set of caps by $\mathcal N_{i,B}$. Splitting the sum
into caps meeting the planes and the remaining caps gives
\begin{equation}\label{pack:split}
 \begin{aligned}
 \sum_i\int_{X_i}|U(\beta f_{\cI_i})|^P
 &\lesssim K^{(n-1)P}\sum_i\cM_{P,A}(f_{\cI_i};\cB_i)\\
 &\quad+\sum_i\sum_{B\in\cB_i}
         \int_B\left|\sum_{\tau\in\mathcal N_{i,B}}U_{i,\tau}\right|^P .
 \end{aligned}
\end{equation}
Only the first term uses the triangle inequality over all
$O(K^{n-1})$ caps.

\begin{lemma}\label{lem:narrow}
Under \eqref{eq:inductive}, for every $\zeta>0$ we have
\begin{equation}\label{pack:narrow}
 \begin{aligned}
 &\sum_i\sum_{B\in\cB_i}
          \int_B\left|\sum_{\tau\in\mathcal N_{i,B}}U_{i,\tau}\right|^P\\
 &\quad\lesssim_{\zeta,A,\delta_0}
 C_{\rm lin}R^{A_0+P\epsilon+C_n\delta_0}
     K^{\zeta-2P\epsilon} W^{P-2}\sum_i e(\cI_i).
 \end{aligned}
\end{equation}
This holds for any choice of $A$ planes on each ball.
\end{lemma}

\begin{proof}
On a given ball use Lemma~\ref{lem:freeze} with $H=K$,
$\omega_0=1/100$, $p=P$ and the caps in $\mathcal N_{i,B}$.
The hypothesis follows from $\lambda\ge R^{1+\epsilon_0}$
and $\kappa<1/1000$. The enlarged balls lie in $2B_R$ for large $R$.
By \eqref{pack:cap-count}, H\"older's inequality on the caps gives
$$
 \begin{aligned}
 \int_B\left|\sum_{\tau\in\mathcal N_{i,B}}U_{i,\tau}\right|^P
 &\lesssim_{\zeta,A} K^{\zeta+(k-3)a_P}
       \sum_{\tau\in\mathcal N_{i,B}}\int_{2B_R}|U_{i,\tau}|^P w_B\\
 &\quad+\operatorname{RapDec}(R) e(\cI_i)^{P/2}.
 \end{aligned}
$$
Here each $\|\beta m_\tau f_{\cI_i}\|_1\lesssim e(\cI_i)^{1/2}$
by the fixed frequency support and synthesis. For each fixed $i,\tau$
sum first over $B$, using $\sum_B w_B\lesssim1$. This leaves the
integral of the same $|U_{i,\tau}|^P$ over $2B_R$.

Fix $i,\tau$ and take $D=K$ and $S=R/K^2$ in \eqref{pack:child}.
In the coordinates
$$
 Y_x=M^\top D_{z,0}(\widehat\omega),\quad Y_t=t/K^2
$$
of Proposition~\ref{prop:geo}, the inverse Jacobian is comparable
to $K^{n+1}$. On the transformed cap, for $z\in 2B_R$,
$$
 \nabla_\xi[\phi^\lambda(z,M\xi)]=Y_x+O(S),\quad |Y_t|\le 2S.
$$
The gradient estimate follows by subtracting the linear term at the
central slope as in \eqref{pack:shear}. Partition $\cI_i(\tau)$
by the cubes of side $S$ containing $M^\top v_T$ in the new spatial
coordinates. Only cubes within distance $C S$ of $Y_x$ contribute up
to a rapidly decreasing error. In fact, for the other cubes the
gradient discrepancy is at least a constant times $S$, whereas the
longest side of the transformed packet has length $O(\sqrt S)$.
Integration by parts in the old unit window as in Lemma~\ref{lem:inherit}
gives an error $\operatorname{RapDec}(R) e(\cI_i)^{1/2}$ after summing
the polynomially many active labels.

At each output point there are boundedly many nearby cubes.
For each cube the corresponding region in $Y$ has diameter $O(S)$,
so it can be covered by a bounded number of balls of radius $S$
with centers in the actual image. Use the preimage $z_c$ of each
such center in \eqref{pack:child}, taking for $\cI$ the entire group
in the cube. The new parameter satisfies
$\lambda/K^2\ge (R/K^2)^{1+\epsilon_0}$ and $S\le R/2$.
By \eqref{eq:inductive} and \eqref{pack:inherit}, summing the group
energies gives
\begin{equation}\label{pack:single-cap}
 \begin{aligned}
 \int_{2B_R}|U_{i,\tau}|^P
 &\lesssim_{\delta_0} C_{\rm lin} R^{C_n\delta_0}
     K^{n+1} K^{1-n} S^{A_0+P\epsilon} W^{P-2} e(\cI_i(\tau))\\
 &\quad+\operatorname{RapDec}(R) e(\cI_i)^{P/2}.
 \end{aligned}
\end{equation}
Thus the sum over all spatial groups costs only the factor $K^2$
from the change of variables and the squared norm of the data.
By \eqref{pack:neighbors}, the energy sum over $\tau$ costs a
bounded factor. The error terms are absorbed as in Lemma~\ref{lem:short}.
Since $(k-3)a_P+2-2A_0=0$ by \eqref{eq:expo}, the remaining power of $K$ is
$\zeta-2P\epsilon$, proving \eqref{pack:narrow}.
\end{proof}

If the labels in the short time estimate have total energy over the
strips at most $R^{o(1)}E_*$, the factor relative to the right hand
side of \eqref{eq:inductive} at radius $R$ is at most a constant times
$R^{C_n\delta_0-\eta P\epsilon+o(1)}$. In \eqref{pack:narrow} one
can use $\sum_i e(\cI_i)\lesssim J E_*$, giving the relative factor
$$
 R^{\eta+C_n\delta_0+o(1)}K^{\zeta-2P\epsilon}.
$$
For fixed $\kappa$, first take $\zeta<P\epsilon/2$, then
$\eta<\kappa P\epsilon/4$ and $C_n\delta_0<\eta P\epsilon/4$,
decreasing $\delta_0$ further if necessary. Both factors tend to zero.
The broad integral in \eqref{pack:split} remains to be estimated
without using $C_{\rm lin}$.

\section{Time intervals and high values of the wave}\label{sec:high}

Work at the root center $0$ with $W_R(f)=1$. For subfamilies
$\cI$ of the active set $\cT$ in \eqref{eq:active} we retain the
notation $f_{\cI}$ and $e(\cI)$ of Section~\ref{sec:root}. Write
$$
 w(\cI)=\sum_{T\in\cI}w_T,\quad
 w_T=R^{-(n-1)/2}e_T .
$$
Thus $e(\cT)=E_*$. The smallest aperture in \eqref{eq:density},
the cutoff in \eqref{eq:active} and the unit aperture test give
\begin{equation}\label{high:weights}
 R^{-2B_0-(n-1)/2}\le w_T\lesssim1,\quad
 w(\cT)=R^{-(n-1)/2}E_*\lesssim R^{(n+1)/2}.
\end{equation}
We use $K=R^\kappa$, $J=\lceil R^\eta\rceil$ and an exponent
$\nu$ for angular refinement. It suffices here that
$0<\kappa<1/1000$, $0<\eta,\nu,d<1/100$ and $2\kappa+\eta<\epsilon_0$.
Constants may depend on these exponents, $B_0$, the dimension and the
uniform bounds of Section~\ref{sec:geo}. All estimates are uniform
in the current scale, the chart and the selected subfamilies.
Here $R^{o(1)}$ denotes a factor bounded by $R^\alpha$ for every
$\alpha>0$ once $R$ is large enough with the other parameters fixed.

\subsection{Assignment to time intervals}

Set $L=R/J$ and $I_i=[iL,(i+1)L)$, $i\in\Z$, keeping the $O(J)$
intervals that meet the time projection of the root ball.
For $\sqrt R\le s\le R$ and $z=(x,t)$ write $T\sim_s z$ if
$$
 |x_T(t)-x|\le C_{\rm p}R^d s .
$$
Here $C_{\rm p}$ is a large fixed constant. We allow spatial centers
in a fixed enlargement of the root ball. Only times in the retained
intervals are needed. They lie in the domain of Lemma~\ref{lem:geometry}.

\begin{lemma}\label{lem:prune}
For each $i$ there is a partition $\cT=\cA_i\cup\cT_i^0$ into
disjoint families such that
\begin{equation}\label{high:assigned}
 \sum_i e(\cA_i)\lesssim \log(2R) E_* .
\end{equation}
For every $z=(x,t)$ with $t\in I_i$ and every $\sqrt R\le s\le R$,
\begin{equation}\label{high:pruned}
 \sum_{\substack{T\in\cT_i^0\\ T\sim_s z}}e_T
 \lesssim R^{C_n(d+\eta)}R^n(s/R)^{n/2}.
\end{equation}
The last estimate persists under any further restriction of $\cT_i^0$.
\end{lemma}

\begin{proof}
First let $z_1,z_2$ have time separation at least $L$. We show that
\begin{equation}\label{high:two}
 \sum_{T\sim_s z_1,\ T\sim_s z_2}e_T
 \le D_s,\quad D_s=C R^{nd}R^n(s/L)^n .
\end{equation}
Set $s'=C_{\rm p} R^d s$. When $s'$ is at least a small fixed
multiple of $L$, use $E_*\lesssim R^n$. Otherwise the presence of
a common label implies $|z_1-z_2|\lesssim |t_1-t_2|$ by the speed
bound in Lemma~\ref{lem:geometry}. Every common label satisfies
$|D_{z_i,0}(\xi_T)-v_T|\lesssim s'$ for $i=1,2$.

Use the frozen spatial frequency $\zeta=\partial_x\phi^\lambda(0,\xi)$
and write $\partial_t\phi^\lambda(0,\xi)=\zeta_n F(\zeta'/\zeta_n)$.
By Proposition~\ref{prop:geo}, on each of a bounded number of
frequency patches the slope change is bi-Lipschitz and the Hessian
of $F$ is uniformly definite on a convex neighborhood of the slopes.
Integrating the phase difference along the segment from $z_2$ to $z_1$
and differentiating in $\zeta'$ gives
$$
 \frac{\partial_{\zeta'}[\phi^\lambda(z_1,\xi(\zeta))-
                    \phi^\lambda(z_2,\xi(\zeta))]}{t_1-t_2}
 =\frac{x_1'-x_2'}{t_1-t_2}+\nabla F(\zeta'/\zeta_n)
       +O_{C^1}(R/\lambda).
$$
The left side is $O(s'/L)$ on the common directions. Subtracting
two such values and using the lower Lipschitz bound for $\nabla F$
shows that the original slopes lie in a cap of aperture
$u\sim s'/L$. We may take $u\ge R^{-1/2}$. The base points have
diameter $O(s'+Ru)=O(Ru)$ since the angular derivative of $D_{z_1,0}$
is $O(R)$. In the short coordinate of the central slope, a packet
box has length $O(1+u\sqrt R)=O(Ru^2)$. Splitting the range of the
short coordinate into $O(u^{-1})$ intervals, we cover these labels by
$O(u^{-1})$ density tests of aperture comparable to $u$. The bound
$O(u^{-1}R^n u^{n+1})$ proves \eqref{high:two}.

Suppose $E_*>0$. Start with every label available on every interval,
and process dyadic radii between $\sqrt R$ and $R$, including both
endpoints. At radius $s$ set $A_s=2(E_*D_s)^{1/2}$. Whenever the
available labels on $I_i$ satisfying $T\sim_s z$ for some common
center $z$ with time in $I_i$ have energy greater than $A_s$, take
all of them. Assign these labels to $I_i$ and its two neighbors,
removing the corresponding available pairs. Only new assignments
are counted. Every selection removes at least one pair.

For this radius denote the successive selected families by
$\cP_j$ and write $M_s=\sum_j e(\cP_j)$. Two selections with the
same or adjacent central intervals are disjoint. The other pairs
have intersection energy at most $D_s$ by \eqref{high:two}.
There are at most $M_s/A_s$ selections. Cauchy--Schwarz applied to
the multiplicity of each label gives
$$
 M_s^2\le E_*\left(M_s+(M_s/A_s)^2D_s\right)
       =E_*M_s+M_s^2/4 .
$$
The new assignments at this radius therefore cost at most
$3M_s\le4E_*$. Summing proves \eqref{high:assigned}. The bound
on the remaining energy persists under all later removals. Taking
the next larger test radius, at most $2s$, and using
$E_*\lesssim R^n$ proves \eqref{high:pruned}. For $E_*=0$ take all
the assigned families empty.
\end{proof}

\subsection{Selection on the remaining intervals}

Divide the root ball by nearest center of the $K^2$-balls in
Section~\ref{sec:root}, breaking ties in a fixed order, and intersect
the resulting sets with the time intervals. Write $\cX$ for the
cells of positive measure. A cell $C$ carries its interval index
$i(C)$ and the complete ball $B_C$ at its assigned center. The
balls have bounded overlap, and a given ball occurs at most once
on each of at most two intervals. Assign $C$ to the cube $Q(C)$ of
the half-open grid of side $\sqrt R$ containing the center of $B_C$.
The cube also carries the index $i(C)$.

For each root label let
$$
 \mathfrak d_T(z)=R^{-1/2}|(D_{z,0}(\xi_T)-v_T)'|
                  +|\xi_T\cdot(D_{z,0}(\xi_T)-v_T)|.
$$
Write $T\sim C$ if $\mathfrak d_T(z)\le R^{5\nu}$ at some $z\in 2B_C$.
Write $T\sim Q$ if $|x_T(t_Q)-x_Q|\le C_n R^{1/2+6\nu}$, where
$(x_Q,t_Q)$ is the cube center. By mixed rank and bounded speed this
test includes the incidences of every cell assigned to $Q$.

We use the weighted incidence sum of Huang~\cite[Section~4.6]{Huang}.
Here we take a single maximum over the cells and the label families
on all the intervals. Given $X\subset\cX$ and $\cI=(\cI_i)_i$ with
$\cI_i\subset\cT_i^0$, let
$$
 \begin{aligned}
 I(X,\cI)&=\sum_{C\in X}\int_C |U(\beta f_{\cI_{i(C)}})|^P,\\
 D(X,\cI)&=\sum_{C\in X}\ \sum_{\substack{T\in\cI_{i(C)}\\T\sim C}} w_T .
 \end{aligned}
$$
The family in the first line stays fixed on the entire interval.

\begin{lemma}\label{lem:stop}
There are $\cX'\subset\cX$ and $\cT_i\subset\cT_i^0$ such that,
with $g_i=f_{\cT_i}$,
\begin{equation}\label{high:selected}
 \sum_i\int_{B_R\cap\{t\in I_i\}}|U(\beta f_{\cT_i^0})|^P
 \le R^{o(1)}\sum_{C\in\cX'}\int_C |U(\beta g_{i(C)})|^P
         +\mathop{\rm RapDec}(R).
\end{equation}
Either each label occurs in at most eight of the families $\cT_i$,
or there are $w_0>0$ and an integer $u\ge1$ such that
\begin{equation}\label{high:selectionweight}
 \sum_{\substack{T\in\cT_{i(C)}\\T\sim C}}w_T\le 2w_0
 \quad(C\in\cX'),\quad
 w_0\#\cX'\lesssim R^{o(1)}Ju\, w(\cT).
\end{equation}
In the second case, for every $T\in\cT_i$ there is an $i'$ with
$|i-i'|\ge3$ and $T\in\cT_{i'}$ such that at least $u$ different
cells $C'\in\cX'$ on $I_{i'}$ satisfy $T\sim C'$.
\end{lemma}

\begin{proof}
By \eqref{high:weights} and the number of cells, every positive $D$
lies between $R^{-C}$ and $R^C$ for a fixed $C$. The contribution
of nonincident packets on the corresponding cells is rapidly
decreasing by Lemma~\ref{lem:atoms}, uniformly in the subfamilies
since there are only polynomially many active labels. Thus a choice
with $D=0$ contributes only a tail. Among the choices with $D>0$
maximize
$$
 I(X,\cI)^{1/P}D(X,\cI)^{-\sigma_R},\quad
 \sigma_R=(\log R)^{-1/2}.
$$
If there is no such choice take all the selected families empty.
Write $I_*,D_*$ for the two quantities at a maximizer. The initial
integral in \eqref{high:selected}, raised to the power $1/P$,
is bounded by $\exp(2C\sqrt{\log R})I_*^{1/P}$ up to a rapid tail.

Divide the cells of the maximizer into dyadic classes according to
their incident weight. Take a class $\cX'$ with weight in
$[w_0,2w_0)$ having the largest integral. For each pair $(T,i)$ of
the maximizer, count the cells of $\cX'$ on $I_i$ incident to $T$.
Group the pairs by the dyadic range $[u,2u)$ of this count. In each
range separate the labels occurring on at most eight intervals
of that range from those occurring on more than eight. Zero weights
and zero counts only cost rapid tails. There are $O(1+\log R)$
positive classes at either division.

The triangle inequality in $\bigoplus_{C\in\cX'}L^P(C)$, with the
$\ell^P$ norm on the sum, selects one part of the pairs with integral
$I'$ and incidence sum $D'$ on $\cX'$ such that
$$
 I_*^{1/P}\lesssim(1+\log R)^{1+1/P}(I')^{1/P}
       +\mathop{\rm RapDec}(R).
$$
Keep all pairs of this part, giving the families $\cT_i$. If the
tail accounts for half the left side we may again use empty
families. Otherwise $D'>0$ and maximality gives
$$
 \frac{D_*}{D'}\le
 \left[C(1+\log R)^{1+1/P}\right]^{1/\sigma_R}
 =\exp\left(O(\sqrt{\log R}\log\log R)\right).
$$
This proves \eqref{high:selected}. The weight on each cell can only
decrease. The lower bound $w_0$ holds before the restriction of
pairs, so
$$
 w_0\#\cX'\le D_*\le R^{o(1)}D'
       \lesssim R^{o(1)} Ju\,w(\cT).
$$
If the selected part uses more than eight intervals for each of
its labels, one interval of the same range is at distance at least
three from each prescribed interval. Its count gives the required
witnesses.
\end{proof}

In the rest of this section we work in the second case of
Lemma~\ref{lem:stop}. Set
\begin{equation}\label{high:lists}
 \cB_i=\{B_C:C\in\cX',\ i(C)=i\}.
\end{equation}
Each record in this list still specifies a cell meeting $I_i$.
Even when we integrate over the entire ball we use $g_i$ for that
record.

\subsection{Counting through a distant cell}

Fix an interval $I_i$. Use a $K^{-1}$-net in the bounded slope
region, and slope balls of radius $C_1/K$ centered on the net.
Take $C_1$ large compared with the net constant and the diameters
of the output caps in units of $K^{-1}$. For each cube $Q$ on
this interval choose a ball $D_Q$ minimizing
$$
 M_Q=\sum_{\substack{T\in\cT_i,\ T\sim Q\\ \omega_T\notin D_Q}}w_T .
$$
For each cell $C$ of $Q$ choose a second ball $D_C$ minimizing
$$
 \mu_C=\sum_{\substack{T\in\cT_i,\ T\sim C\\
                       \omega_T\notin D_Q\cup D_C}}w_T .
$$
Keep $D_Q$ fixed in this second minimization. A cap $\tau$ is
admissible on $C$ if its whole slope support misses both balls
enlarged by $C_2R^{-1/2}$, with $C_2$ larger than the angular width
constant of the root atoms. Only a bounded number of caps fail this
condition. For each such cap take a $(k-1)$-plane through one of its
directions at the center of $B_C$. By \eqref{eq:broad} these planes
exclude all the caps that fail the condition.

For a fixed cap $\tau$ set $\cT_{i,\tau}=\cT_i(\tau)$ as in
\eqref{pack:neighbors}, including all windows meeting the cap
support. For every admissible $\tau$ on $C$,
\begin{equation}\label{high:admissible}
 \sum_{\substack{T\in\cT_{i,\tau}\\ T\sim C}} w_T\le\mu_C .
\end{equation}
Also, keeping $D_Q$ but replacing $D_C$ by a ball centered at the
net point nearest the center of $\tau$, we find incident labels of
weight at least $\mu_C$ whose slopes are at distance $\gtrsim K^{-1}$
from the entire cap. The union of these covering labels in $Q$
has weight at most $M_Q$. The covering labels need not belong to
admissible caps. The two minimizations do not change $g_i$.

Group the cells of $\cX'$ on $I_i$ by $M_Q\in[M_0,2M_0)$ and
$\mu_C\in[\mu,2\mu)$, with dyadic $M_0,\mu>0$. If either weight
vanishes, \eqref{high:admissible} and Lemma~\ref{lem:atoms} leave
only a rapid tail on all admissible caps. For a nonempty group
let $\cQ$ be its cubes and let
$$
 L_0=\max_{T\in\cT_i}\#\{Q\in\cQ:T\sim Q\}.
$$

\begin{lemma}\label{high:brush}
With these choices,
\begin{equation}\label{high:brushbound}
 L_0 M_0\mu\lesssim
 J^{n+1}K^{2n+2} R^{(n+1)/2+17n\nu+o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
Take a label attaining $L_0$ as the stem. In each of its $L_0$
cubes delete the ball centered nearest the stem slope. The remaining
labels incident to the cube have weight at least $M_0$, by minimality.
For each such $T$ count triples $(Q,T,C')$ with $C'$ one of the
$u$ distant witnesses in Lemma~\ref{lem:stop}, with weight $w_T$.
Their total weight is at least $L_0 M_0 u$. This uses the distant
witnesses for the pair $(T,i)$ even if $T$ meets no selected fine
cell in $Q$.

Fix the distant cell with ball center $(y',t')$, and divide all
space and time coordinates by $R$ for this count. Denote the stem
by $(x_0(s),s)$, its frozen spatial velocity by $v_0$, and the
velocity of slope $\omega$ frozen at the center of the chart ball
by $v(\omega)$. If $s$ is the central time of a candidate cube, then
$|s-t'|\gtrsim J^{-1}$, since the shifts of centers are
$O(R^{-1/2}+K^2/R)$. The position at time $t'$ of the ray launched
from $x_0(s)$ at time $s$ with slope $\omega$ is
\begin{equation}\label{high:flow}
 F(s,\omega)=x_0(0)+s v_0+(t'-s)v(\omega)+O_{C^1}(R/\lambda).
\end{equation}
Indeed, by Proposition~\ref{prop:geo} and Lemma~\ref{lem:geometry}
the spatial velocity field differs from $v(\omega)$ in $C^1$ by
$O(R/\lambda)$ on the bounded rescaled domain. The derivative of
the flow in its initial position is $I+O(R/\lambda)$, by its
variational equation. Differentiation in the initial time along
the stem applies this matrix to the difference of the stem and
launch velocities. Differentiation in $\omega$ integrates
$\partial_\omega v(\omega)+O(R/\lambda)$ against the derivative
of the flow from the integration time to $t'$. These bounds prove
\eqref{high:flow}. Both rays at time $s$ are within
$O(R^{-1/2+6\nu})$ of the cube center. By stability of the flow
and the fine incidence at $C'$,
$$
 |F(s,\omega_T)-y'|\lesssim R^{-1/2+6\nu}.
$$

Compare two candidates on the same side of $t'$. Write
$l_j=|t'-s_j|$ with $l_1\ge l_2$. Up to a common sign the frozen
difference is
$$
 A=(l_1-l_2)(v(\omega_1)-v_0)
      +l_2(v(\omega_1)-v(\omega_2)).
$$
Pair with the supporting normal of the frozen velocity surface
at $v(\omega_1)$, namely the spatial part of
$\Sigma_0(\widehat\omega_1)$. By \eqref{geo:convex} the two
summands have the same sign in this pairing, and the first has absolute value at
least $c(l_1-l_2)K^{-2}$ by separation from the stem. Thus
$|s_1-s_2|\lesssim K^2|A|$. Subtract the first term and use
$l_2\gtrsim J^{-1}$ and the lower Lipschitz bound for the velocity
to obtain
$$
 |s_1-s_2|+|\omega_1-\omega_2|\lesssim JK^2|A|.
$$
The $C^1$ error in \eqref{high:flow} is absorbed since
$JK^2R/\lambda=o(1)$. The diameter of the candidate pairs on
either side is therefore $O(JK^2 R^{-1/2+6\nu})$.

The time grid and the original slope grid have spacings comparable
to $R^{-1/2}$ in these units. There are
$O((JK^2 R^{6\nu})^n)$ choices of the time and slope together.
At fixed time the stem can meet $O(R^{6n\nu})$ cubes. Finally,
in the original units a fixed slope and the distant witness
determine the transverse and short coordinates of $v_T$ up to
$O(R^{1/2+5\nu}+K^2)$ and $O(R^{5\nu}+K^2)$, respectively.
The dual lattice thus gives $O(K^2R^{5n\nu})$ labels. Using
\eqref{high:weights} we obtain
$$
 L_0M_0u\lesssim J^n K^{2n+2}R^{17n\nu}\#\cX'.
$$
Now $\mu\le 2w_0$. Multiplication by $\mu/u$ and
\eqref{high:selectionweight} prove \eqref{high:brushbound}.
\end{proof}

\subsection{Restriction to transverse slabs}

Fix the interval, the dyadic group and a cap $\tau$. Write $Y$
for the union of the complete balls of this group on which $\tau$
is admissible, and set $F_\tau=U(\beta m_\tau g_i)$.

\begin{lemma}\label{high:slabs}
For these choices,
\begin{equation}\label{high:square}
 \int_Y |F_\tau|^2\lesssim
 J^{n+1}K^{9n+4}R^{(n+1)/2+(17n+5)\nu+o(1)}
       \mu^{-2}E_* .
\end{equation}
\end{lemma}

\begin{proof}
For each $Q\in\cQ$ take the family
$\cI_Q=\{T\in\cT_{i,\tau}:T\sim Q\}$ and set $E_Q=e(\cI_Q)$.
The function $F_Q=U(\beta m_\tau f_{\cI_Q})$ agrees with
$F_\tau$ up to a rapid tail on all the balls assigned to $Q$,
by Lemma~\ref{lem:atoms}. We have
$$
 \sum_{Q\in\cQ} E_Q\le L_0 E_* .
$$
For a covering label $T$ in this cube, every ball it covers lies
in one slab $\Pi_{T,Q}$ of thickness $C(K^2+R^{5\nu})$ with normal
$\Sigma_{z_Q}(\xi_T)$, where $z_Q=(x_Q,t_Q)$. Indeed Euler's
identity gives the short coordinate as
$\phi_0(z,\xi_T)-\xi_T\cdot v_T$. Its first order Taylor expansion
at $z_Q$ has error $O(R/\lambda)$ on twice the cube, and the
passage from an incidence point to the entire ball costs $O(K^2)$.

We prove
\begin{equation}\label{high:single}
 \int_{2Q\cap\Pi_{T,Q}} |F_Q|^2
 \lesssim K^{7n+2}R^{5\nu} E_Q .
\end{equation}
Let $\pi$ be the orthogonal projection onto the space parallel to
the slab. For all slopes of $\tau$ the unit normal of the
frequency surface at $\Sigma_{z_Q}(\xi)$ has scalar product of
absolute value $\gtrsim K^{-2}$ with the unit normal of the slab.
This follows from \eqref{geo:convex},
since the covering slope is separated from the whole cap by
$\gtrsim K^{-1}$. The least singular value of $\pi$ on the tangent
space is this absolute scalar product. By mixed rank, the least
singular value of $\partial_\xi(\pi\Sigma_{z_Q})$ is therefore
$\gtrsim K^{-2}$.

Partition the frequency support into $O(K^{3n})$ pieces of
diameter at most $cK^{-3}$ with $c$ small. On one such piece
the mean value estimate about its center gives
$$
 |\pi(\Sigma_{z_Q}(\xi)-\Sigma_{z_Q}(\xi'))|
 \gtrsim K^{-2}|\xi-\xi'|.
$$
On each parallel section localize smoothly at radius $C\sqrt R$,
with the cutoff equal to one on the section of $2Q$. The variation
of the displayed projected difference over this region is
$O((\sqrt R/\lambda)|\xi-\xi'|)$. After scaling the section to
unit size and dividing the phase difference by
$\sqrt R|\xi-\xi'|$, its derivative in the direction of the
frozen projected difference is bounded below by $c'K^{-2}$,
and higher derivatives are bounded. Integrating by parts $n+1$
times in this direction gives the Gram kernel bound
$$
 C R^{n/2}\left(1+\sqrt R K^{-4}|\xi-\xi'|\right)^{-n-1}.
$$
Each integration costs at most $CK^4$ apart from the phase scale.
Schur's test costs $O(K^{4n})$. Cauchy--Schwarz over the pieces
costs $O(K^{3n})$ in the squared norm. Integration in the normal
coordinate costs $O(K^2R^{5\nu})$. The squared norm of
$\beta m_\tau f_{\cI_Q}$ is $O(E_Q)$ by synthesis, proving
\eqref{high:single}.

Use the weight $\mu$ of the transverse cover on each ball.
For fixed $Q,T$ the balls have bounded overlap, and their
integrals are estimated using this one function $F_Q$. The
covering labels in the cube have total weight at most $2M_0$.
Thus
$$
 \mu\int_Y|F_\tau|^2
 \lesssim K^{7n+2}R^{5\nu} M_0 L_0 E_*
       +\mathop{\rm RapDec}(R).
$$
Equation \eqref{high:brushbound} gives \eqref{high:square}. Here
and below, for a nonempty group all positive weights and $E_*$
have polynomial lower bounds by \eqref{high:weights}. This
absorbs the rapid tails after division by a weight.
\end{proof}

\subsection{Weighted decoupling}

We use the angular refinement in \cite[Section~4.5]{Huang} for
the same cap function on $Y$. We give the weight transfer explicitly
since the incidences refer to the original atoms even at the last step.

\begin{lemma}\label{high:weighted}
For every $\theta>0$,
\begin{equation}\label{high:q}
 \int_Y |F_\tau|^q
 \lesssim_\theta R^{1+\theta/2+9n\nu q/2}
             \mu^{2/(n-1)} E_* .
\end{equation}
\end{lemma}

\begin{proof}
Set $\gamma=q/2-1=2/(n-1)$. Choose a dyadic $H$ in
$[R^\nu,2R^\nu)$, set $H_j=H^j$, and let $j_*$ be the largest
integer with $H_{j_*}\le R^{1/2-4\nu}$. Partition the original
slopes into a fixed number of initial cubes. Take their side length
small enough that each cube after rescaling lies inside the enlarged
frequency patch of Proposition~\ref{prop:geo}. Divide each edge into
$H$ equal parts at every step.
Write $T\prec\alpha$ if $\omega_T$ belongs to the half-open
cube $\alpha$ at level $j$. Use only labels in $\cT_{i,\tau}$.
Define
$$
 F_T=U(\beta m_\tau c_T a_T),\quad F_\alpha=\sum_{T\prec\alpha}F_T .
$$
The cap multiplier has been included once in $F_T$. The functions
at the next level sum exactly to the parent function.

Choose $B_1>2B_0+(n-1)/2+1$. For $\alpha$ at level $j$ set
\begin{equation}\label{high:nodeweight}
 \mathfrak w_\alpha(z)=R^{-B_1}H_j^{-(n-1)}
 +\sum_{T\prec\alpha}w_T
    \ind_{\{\mathfrak d_T(z)\le(2j_*+2-j)R^{4\nu}\}} .
\end{equation}
The first summand is positive and the corresponding terms for
the children add to the parent term. On $Y$ the initial weights
are $\lesssim\mu$ by \eqref{high:admissible} and
\eqref{high:weights}.

For $j<j_*$ and a parent $\alpha$, use the angular coordinates
of Proposition~\ref{prop:geo} at its central slope $\omega$ with
factor $H_j$. In these coordinates take a separated cover by
balls $B'$ of radius $H^2$ centered in the image of
$$
 \Omega_j=B(0,5R/4+jR^{1-4\nu}) .
$$
Write $B'^+$ for the concentric ball of radius $H^2R^\nu$.
We identify each ball with its inverse image when using the
original volume element. For any two points $z,z'$ of the enlarged
ball write $\Delta(\xi)=\phi^\lambda(z,\xi)-\phi^\lambda(z',\xi)$.
The coordinate definition and mixed rank give
$$
 \begin{aligned}
 |\partial_{\xi'}\Delta(\widehat\omega)|&\lesssim H_j H^2R^\nu,
 &|\Delta(\widehat\omega)|&\lesssim H^2 R^\nu,\\
 |z-z'|&\lesssim H_j^2 H^2 R^\nu
 & &\lesssim R^{1-5\nu}.
 \end{aligned}
$$
Thus $B'^+\subset\Omega_{j+1}$ and all the domains lie in $2B_R$
for large $R$. These are local coordinates about each ball.
For a fixed parent all choices of the origin differ by translations
in the angular coordinates.

The slope of any $T\prec\alpha$ is within $O(H_j^{-1})$ of
$\omega$. Taylor expansion in slope gives
$|\partial_{\xi'}\Delta(\xi_T)|\lesssim H_jH^2 R^\nu$.
For $\Delta(\xi_T)$ the linear and quadratic terms are bounded by
$C H_j H^2R^\nu H_j^{-1}$ and $C|z-z'|H_j^{-2}$, respectively.
Using homogeneity for the short coordinate we obtain
$$
 |\mathfrak d_T(z)-\mathfrak d_T(z')|
 \lesssim H^2R^\nu(1+H_j/\sqrt R)< R^{4\nu}.
$$
Each label entering a child's weight anywhere in $B'^+$ therefore
enters the parent's weight everywhere in $B'$. Since the label
sets of the children are disjoint,
\begin{equation}\label{high:monotone}
 \sum_{\alpha'\subset\alpha}\sup_{B'^+}\mathfrak w_{\alpha'}
       \le\inf_{B'}\mathfrak w_\alpha ,
\end{equation}
where the sum is over the immediate children.

In the parent coordinates the children have angular width $O(H^{-1})$
and their centers are separated by $\gtrsim H^{-1}$. The extension
of the actual root supports beyond their assigned cubes costs
$O(H_j R^{-1/2})$ in angle, which is $O(H^{-1})$. The parameter
in these coordinates is $\lambda'=\lambda/H_j^2$. In particular,
$$
 H^4R^{2\nu}/\lambda'\lesssim R^{-2\nu-\epsilon_0}.
$$
Lemma~\ref{lem:freeze} applies with $\omega_0=\nu$, $p=q$ and
$\sigma=\theta$. Write $w_{B'}$ for the weight in
\eqref{pack:freeze} pulled back by the parent coordinates. Returning
to the original volume element on both sides, we obtain
\begin{equation}\label{high:local}
 \begin{aligned}
 \int_{B'}|F_\alpha|^q
 &\lesssim_\theta H^\theta
     \left(\sum_{\alpha'\subset\alpha} X_{\alpha'}^2\right)^{q/2}
                 +\mathop{\rm RapDec}(R),\\
 X_{\alpha'}^q&=\int_{B'^+}|F_{\alpha'}|^q w_{B'} .
 \end{aligned}
\end{equation}
The volume factor comparable to $H_j^{n+1}$ is common to the
two sides. The frequency data after the change of variables have
polynomially bounded $L^1$ norms, by synthesis, compact support
and the inclusion of the frequency Jacobian. The factor $m_\tau$
remains in the data throughout, so this use of
Lemma~\ref{lem:freeze} incurs no power of $K$.

For $b_{\alpha'}=\sup_{B'^+}\mathfrak w_{\alpha'}$ we have
$$
 \left(\sum_{\alpha'}X_{\alpha'}^2\right)^{q/2}
 \le \left(\sum_{\alpha'}b_{\alpha'}\right)^\gamma
             \sum_{\alpha'} X_{\alpha'}^q b_{\alpha'}^{-\gamma}.
$$
Divide \eqref{high:local} by $(\inf_{B'}\mathfrak w_\alpha)^\gamma$.
Equation \eqref{high:monotone} controls the first factor on the right,
and $b_{\alpha'}^{-\gamma}\le \mathfrak w_{\alpha'}^{-\gamma}$ on $B'^+$.
The pulled back weights have bounded sum for each parent. Since
each child belongs to only one parent, we get
$$
 \mathcal J_j\lesssim_\theta H^\theta \mathcal J_{j+1}+\mathop{\rm RapDec}(R),\quad
 \mathcal J_j=\sum_{\alpha\text{ at level }j}\int_{\Omega_j}
                     |F_\alpha|^q \mathfrak w_\alpha^{-\gamma}.
$$
The positive first term of \eqref{high:nodeweight} bounds every
inverse weight by a fixed polynomial, so that all the errors above
remain rapidly decreasing. There are $O_\nu(1)$ levels and
$H^{j_*\theta}\le R^{\theta/2}$.

At the last level $H_{j_*}\gtrsim R^{1/2-5\nu}$. A cube contains
$O(R^{5(n-1)\nu})$ slopes of the original grid. At a given point
and a fixed slope, the lattice in the thin coordinates contributes
$O_\nu(R^{4n\nu})$ positions satisfying the test in
\eqref{high:nodeweight}. The other terms are rapidly decreasing
by Lemma~\ref{lem:atoms}, since the derivatives of $m_\tau$ in
the thin window coordinates are bounded, with transverse cost
$O(K/\sqrt R)$. With $N_*\lesssim_\nu R^{9n\nu}$ the bound for the
number of remaining terms, Cauchy--Schwarz followed by the preceding
weighted H\"older inequality gives
$$
 |F_\alpha(z)|^q \mathfrak w_\alpha(z)^{-\gamma}
 \lesssim N_*^{q/2}\sum_{T\prec\alpha}w_T^{-\gamma}|F_T(z)|^q
       +\mathop{\rm RapDec}(R).
$$
The window volume and \eqref{eq:fixedtime} yield
$$
 \|F_T\|_\infty\lesssim w_T^{1/2},\quad
 \int_{2B_R}|F_T|^2\lesssim R e_T .
$$
Since $(q-2)/2=\gamma$, the power of $w_T$ cancels and
$\mathcal J_{j_*}\lesssim_\nu R^{1+9n\nu q/2} E_*$. Finally $Y\subset\Omega_0$,
and the bounded number of initial cubes with weight $O(\mu)$ there
gives $\int_Y|F_\tau|^q\lesssim\mu^\gamma \mathcal J_0$. This proves
\eqref{high:q}.
\end{proof}

\subsection{The contribution above the truncation height}

\begin{proposition}\label{prop:high}
In the second case of Lemma~\ref{lem:stop}, for the inputs $g_i$
and lists \eqref{high:lists} there is a fixed integer $A_h$ such
that for every $\theta>0$,
\begin{equation}\label{high:result}
 \sum_i\cM_{h,A_h}(g_i;\cB_i)
 \lesssim_\theta K^{C_n}J^{C_n}
 R^{(3n-1)/(2n)+C_n\nu+\theta+o(1)} E_* .
\end{equation}
For $\ell$ as in \eqref{eq:expo} define
$$
 \Phi(v)=\min\{v^P,R^{\ell(P-r)}v^r\}\quad(v\ge0).
$$
For every positive integer $A$,
\begin{equation}\label{high:split}
 \begin{aligned}
 \sum_i\cM_{P,A+A_h}(g_i;\cB_i)
 &\le \sum_i\cM_{\Phi,A}(g_i;\cB_i)\\
 &\quad +R^{\ell(P-h)}\sum_i\cM_{h,A_h}(g_i;\cB_i).
 \end{aligned}
\end{equation}
The second term is bounded by the right side of
\eqref{high:result} with $(3n-1)/(2n)$ replaced by $A_0$.
\end{proposition}

\begin{proof}
On the same set $Y$ for the same cap function $F_\tau$ use
H\"older's inequality with weights $1/n$ and $(n-1)/n$ on
\eqref{high:square} and \eqref{high:q}. The exponent on the left
is $2/n+(n-1)q/n=h$. On the right the powers of $\mu$ cancel,
and the principal power of $R$ is
$$
 \frac{n+1}{2n}+\frac{n-1}{n}=\frac{3n-1}{2n}.
$$
This yields
$$
 \int_Y |F_\tau|^h\lesssim_\theta J^{1+1/n}K^{9+4/n}
   R^{(3n-1)/(2n)+C_n\nu+\theta/2+o(1)} E_* .
$$
On every ball take the bounded number of planes excluding its
inadmissible caps, increasing their number to a common $A_h$ if
needed. Bound the remaining maximum by a sum over the caps.
The complete balls have bounded overlap on each interval, and
\eqref{high:weights} gives $O((1+\log R)^2)$ positive groups there.
Summing over the groups, the $O(K^{n-1})$ caps and the $O(J)$
intervals proves \eqref{high:result}.

For $v\le R^\ell$ we have $\Phi(v)=v^P$, and for $v\ge R^\ell$
we have $v^P\le R^{\ell(P-h)}v^h$ since $h>P$. On each ball
take the union of the two minimizing families of planes on the
right of \eqref{high:split}. Every remaining cap is allowed in
both maxima, proving the inequality. The identity
$$
 (3n-1)/(2n)+\ell(P-h)=A_0
$$
gives the last assertion. In particular the first term in
\eqref{high:split} uses the full $g_i$ on every ball of $\cB_i$.
\end{proof}

\section{Polynomial partitioning and transverse concentration}\label{sec:partition}

\subsection{Packets tangent to a complete intersection}

We use polynomial partitioning in the form developed for broad estimates in
\cite{Guth,GHI}. For the cone we test tangency at every nearby point of the variety.
This gives simultaneous restrictions on the frequency support even when the tangent
spaces vary substantially. We also keep the coefficients of one packet expansion
when we pass to translates of the variety. In this way the estimate for one
translate and the estimate for their sum apply to the same coefficients.

Write $z=(x,t)\in\R^n\times\R$ and $I(y,S)=[y_t-4S,y_t+4S]$, where $y_t$ is
the last coordinate of $y$. Throughout this section $S$ is a sufficiently large
packet scale, $\lambda\ge S^{1+\epsilon_0}$, and the phase is as in
Proposition~\ref{prop:geo}. We use the isotropic frames of Lemma~\ref{lem:atoms}.
At center $y$ the input and its energy are
$$
f=\sum_{T\in\cT} c_T a_T,\quad E=\sum_{T\in\cT}|c_T|^2,\quad
|v_T|\le C_0 S .
$$
The coefficients are arbitrary. Synthesis gives $\|f\|_2^2\le E$.
We take $C_0$ large enough to include all the packets meeting a ball in the
list in the sense of \eqref{eq:contact}. In fact the centers of these balls belong
to $B(y,S)$ and $|D_{z,y}(\xi)|\lesssim |z-y|$. The phase and the spatial
inverse in the equation for the core are defined on a fixed enlargement, chosen
after $C_0$, so that every such core extends over $I(y,S)$. By
Lemma~\ref{lem:geometry},
$$
\dot\Gamma_T(t)=G_{\Gamma_T(t)}(\xi_T),\quad
1\le|\dot\Gamma_T(t)|\le C_{\rm vel},\quad
|\Gamma_T^{(i)}(t)|\lesssim_i\lambda^{1-i}\quad (i\ge2).
$$

Let $k\le m\le N$, $l=N-m$, and let $Z$ be a transverse complete intersection
of dimension $m$. Thus $Z$ is the common zero set of $l$ real polynomials
whose gradients are independent at every point of $Z$. We take $Z=\R^N$ if $l=0$.
Its degree bound $B_m$ refers to the maximum of the degrees of the defining
polynomials. Set $w=S^{1/2+\delta_m}$.
For fixed $C_{\rm near}\ge100$ and $0<c_{\rm tan}<1$ we say that the packets are tangent
to $Z$ at scale $S$ if, for every $T$ and $t\in I(y,S)$,
\begin{equation}\label{tree:tangent}
\begin{aligned}
\dist(\Gamma_T(t),Z)&\le w,\\
\dist(\dot\Gamma_T(t),T_z Z)&\le c_{\rm tan}w/S
\quad (z\in Z,\ |z-\Gamma_T(t)|\le C_{\rm near}w).
\end{aligned}
\end{equation}
Here we measure the distance of the velocity vector itself to the tangent
space. The second condition includes points $z$ with last coordinate different
from $t$.

We write $\cM_{\Psi,A}^y(f;\cB)$ for \eqref{eq:broad} with center $y$.
We use a fixed list $\cB$ of complete $K^2$-balls with $K^2/4$-separated
centers in $B(y,S)$, or a sublist of it. The caps $m_\tau$ and their direction
sets at each ball center stay fixed when we remove coefficients. We shall use
nonnegative increasing functions $\Psi$ satisfying
$$
\Psi(s+t)\le16(\Psi(s)+\Psi(t)),\quad
\Psi(s)\le s^p\quad(s,t\ge0),\quad 2\le p\le4 .
$$
These include $s^p$ and the truncation $\Phi$ used in Section~\ref{sec:finish},
the latter with $p=P$. We write $\cM$ for $\cM_{\Psi,A}^y(f;\cB)$.
We assume
$$
0<\delta_m<\delta_{m-1}/10,\quad \delta_{m-1}<1/100,\quad
0<d,\delta_*<\delta_m/100,\quad K\le S^{\delta_*}.
$$
A packet meeting a ball has core within $S^{1/2+d}$ of its center at
the center time, up to the fixed constant in \eqref{eq:contact}.
The sum over the other packets on that ball is
$\mathop{\rm RapDec}(S)\sqrt E$ after any of the multipliers $\beta m_\tau$,
by Lemma~\ref{lem:atoms} and Cauchy--Schwarz. All estimates for errors
below are relative to the energy of the current input. Polynomially many
balls, angular sectors or packet indices can be included by increasing the
order of decay.

We use one further observation about the broad functional. If the outputs
of two inputs differ on each ball by at most
$\mathop{\rm RapDec}(S)\sqrt E$ in every cap, we can estimate the first
mass by $16$ times the second, up to $\mathop{\rm RapDec}(S)E^{p/2}$.
Indeed, use the minimizing planes for the second input on each ball.
If the first output is a sum of two outputs up to such an error, use the
union of the two minimizing families, with at most $A$ planes in all.
The fixed cap sets allow both comparisons, including balls on which the
initial choice of maximizing cap changes.

\subsection{The cellular alternative}

\begin{lemma}\label{lem:cell}
Suppose \eqref{tree:tangent} holds. For every sufficiently large integer $D$
at least one of the following alternatives holds.

\begin{enumerate}
\item There are disjoint sublists $\cB_i$ of $\cB$ and inputs $f_i$ obtained
by keeping the coefficients of the packets meeting some ball of $\cB_i$.
With $E_i$ the energy of this restriction, we have
\begin{equation}\label{tree:cell}
\begin{aligned}
\cM&\le C_{\rm mass}\sum_i\cM_{\Psi,A}^y(f_i;\cB_i)
+\mathop{\rm RapDec}(S) E^{p/2},\\
\sum_i E_i&\le C_{\rm hit} D E,\quad
\max_i E_i\le C_{\max}D^{-(m-1)} E .
\end{aligned}
\end{equation}
There are $O_N(D^m)$ sublists. The three displayed constants depend only
on $N$ and $\epsilon_0$.

\item There is an $(m-1)$-dimensional transverse complete intersection $Y$
in $Z$ of degree bound $C_{\rm alg}\max(B_m,D)$ and a sublist $\cB'$ of
balls contained in the $C_4w/20$-neighborhood of $Y$, with
\begin{equation}\label{tree:near}
\cM\le C_N(1+\log D)\cM_{\Psi,A}^y(f;\cB')
+\mathop{\rm RapDec}(S) E^{p/2}.
\end{equation}
The constants $C_4$ and $C_{\rm alg}$ can be chosen in terms of $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Discard the balls met by no packet, at the cost of the error just described.
For each remaining $B$ choose $z\in Z$ within $2w$ of $z_B$.
By Cauchy--Binet there is a coordinate projection $\pi$ to $\R^m$ such that
$|\det(\pi|_{T_z Z})|\ge c_N$ in orthonormal bases. Retain the balls for
one projection carrying at least a fraction $\binom{N}{m}^{-1}$ of the remaining
mass. When $m=N$ take the identity. Write $\mu$ for the sum of the broad
masses of this sublist. If it is zero the first alternative holds with
an empty list.

Distribute the mass of each retained ball uniformly on the full ball
and project this measure by $\pi$. The resulting finite measure on
$\R^m$ is absolutely continuous. Choose $L$ so that $2^L\sim D^m$.
At stage $i$ bisect the restrictions to the at most $2^{i-1}$ preceding
sign patterns with a polynomial $Q_i$ of degree at most
$C_m2^{(i-1)/m}$. Indeed, the dimension of this polynomial space exceeds
$2^{i-1}$ for a suitable $C_m$. The differences of the masses on the two
sides define a continuous odd map on its unit sphere, since every nonzero
polynomial has null zero set. Borsuk--Ulam gives the bisection.
The sum of the degrees is $O_m(D)$. Perturb each polynomial by a small
constant so that zero is a regular value of $(Q_i\circ\pi)|_Z$. By Sard's
theorem these constants can be arbitrarily small. We may thus keep the
mass on which any sign changes below $D^{-m}\mu$ by absolute continuity.
Each resulting sign pattern has mass at most $C_N D^{-m}\mu$.

Call a ball far if its distance from all the sets $\{Q_i\circ\pi=0\}$
exceeds $w/10$. If the far balls account for at least half of $\mu$, group
them by sign pattern. Since each such ball lies entirely in one pattern,
its full mass enters the corresponding group estimate. To count the groups
met by a packet, approximate $\Gamma_T$ over $I(y,S)$ by its Taylor
polynomial graph of degree $J_0>2/\epsilon_0+2$, keeping the last
coordinate equal to time. The errors in position and velocity are at most
\begin{equation}\label{tree:curve}
C S(S/\lambda)^{J_0},\quad C(S/\lambda)^{J_0},
\end{equation}
respectively. At the time of contact with a far ball the graph has the
same signs as the ball, since the error plus the tube width is $o(w)$.
If one factor vanishes identically on the graph the packet meets no far
ball. Otherwise the total number of roots on the graph is at most
$J_0\sum_i\deg Q_i$. This proves the sum bound in \eqref{tree:cell}.

The groups with $E_i>C_{\max}D^{-(m-1)}E$ number at most
$(C_{\rm hit}/C_{\max})D^m$. By the mass bound per group they carry at
most $\mu/4$ if $C_{\max}$ is sufficiently large. Keep the remaining far
groups and use the comparison of masses on their disjoint sublists.
This gives \eqref{tree:cell}. None of the three constants uses the
degree of the old variety or the constants in the error bounds.

If the far balls carry less than $\mu/2$, choose a factor $Q$ for which
the balls within $w/10$ of its pulled back zero set account for at least
$\mu/(2L)$. For each of these balls the chosen point $z\in Z$ projects
within $C_Nw$ of $\{Q=0\}$. If $m=N$ take $Y=\{Q=0\}$.
For $m<N$ let $I$ denote the coordinates of $\pi$ and let $B(z)$
temporarily denote the matrix with rows the gradients of the equations for
$Z$. Its columns indexed by $I^c$ form $B_{I^c}(z)$. By complementary minors,
$$
F(z)=|\det(\pi|_{T_zZ})|^2
=\frac{\det(B_{I^c}(z))^2}{\det(B(z)B(z)^\top)}.
$$
Choose a regular value $c\in(c_N^2/9,c_N^2/4)$ of $F|_Z$.
Starting at $z$, lift the line segment from $\pi z$ to a nearest zero of
$Q$, as long as $F>c$. All singular values of the restricted projection
are at most one, so its least singular value is at least $\sqrt c$ along
the lift. The length of the lift is at most $C_N w/\sqrt c$.
At a finite endpoint the lift has a limit in $Z$ by closedness. Unless
the segment has been lifted in full or $F=c$ has been reached, the local
inverse theorem continues the lift. Thus the ball lies within $O_N(w)$
of one of the two sets
$$
Z\cap\{Q\circ\pi=0\},\quad
Z\cap\{\det(B_{I^c})^2-c\det(BB^\top)=0\}.
$$
For the second equation its differential along $Z$ on its zero set is
$\det(BB^\top)\,dF$. Both sets, when nonempty, are transverse complete
intersections. The new degrees are bounded by $C_N D$ and $2l(B_m-1)$,
respectively. Retain the set accounting for more of the mass and take
$C_4$ sufficiently large to include the entire balls in the indicated
neighborhood. This proves \eqref{tree:near}.
\end{proof}

\subsection{The two families at a wall}

In the second alternative of Lemma~\ref{lem:cell}, fix
\begin{equation}\label{tree:wallscale}
\begin{aligned}
\rho^{1/2+\delta_{m-1}}&=C_4 w,\quad
\beta_m=\frac{\delta_{m-1}-\delta_m}{1/2+\delta_{m-1}},\\
S^{3/4}\le S^{1-\beta_m}&\le\rho\le S^{1-\beta_m/2}\le S/10,\quad
u=\rho^{1/2+\delta_m}.
\end{aligned}
\end{equation}
The inequalities hold for sufficiently large $S$.
The thickness $C_4w$ refers to $Y$, while $u$ is the thickness for a
translate of the old $m$-dimensional variety. Choose $\rho/4$-separated
centers $y'$ in $B(y,2S)$ and assign each ball of $\cB'$ to one center
with the full ball inside $B(y',\rho/2)$. This is possible using a maximal
separated set since $K^2=o(\rho)$. Denote its sublist by $\cB_{y'}$.
In particular $I(y',\rho)\subset I(y,S)$.

For $y'$ keep only packets meeting the assigned list. With $c'>0$ small
enough in terms of $c_{\rm tan}$ and $C_{\rm vel}$, test whether
\begin{equation}\label{tree:newwall}
\begin{aligned}
\dist(\dot\Gamma_T(t),T_zY)&\le c' C_4w/\rho\\
&\text{for every } t\in I(y',\rho),\ z\in Y
\text{ with } |z-\Gamma_T(t)|\le 2C_{\rm near} C_4w .
\end{aligned}
\end{equation}
Call the packets passing this test tangential, and the others transverse,
relative to $Y$ and $y'$. Write $E_{y'}$ for the energy of the
\emph{old} transverse packets at $y'$. Both families are still tangent
to $Z$ in the sense of \eqref{tree:tangent}.

For either family $\cP$ the new coefficients are always obtained from
the full expansion at $y'$,
\begin{equation}\label{tree:reanalysis}
h_{\cP}(\xi)=e^{i\phi_y(y',\xi)}
\sum_{T\in\cP}c_Ta_T(\xi),\quad
c'_{T'}=\langle h_{\cP},a_{T'}^\rho\rangle .
\end{equation}
The new frame reconstructs $h_{\cP}$ on the support of $\beta$.
The factor in \eqref{tree:reanalysis} gives
$U_{y'}(\beta m_\tau h_{\cP})=U_y(\beta m_\tau\sum_{T\in\cP}c_T a_T)$.
A child packet is compatible with an old packet if their windows intersect
and
\begin{equation}\label{tree:compatible}
|v_T-D_{y',y}(\xi_T)-v_{T'}|\le C S^{1/2+d}.
\end{equation}
The constant is fixed. By Lemma~\ref{lem:transfer} all other matrix entries
decay rapidly. The sign in this test comes from the gradient
$D_{y',y}(\xi)-v_T+v_{T'}$ in the inner product.
When retaining a coordinate we keep the value in \eqref{tree:reanalysis},
including the contributions from all its parents.

\begin{lemma}\label{lem:wall}
Let $A'\ge A_{\min}$ and $A\ge2A'$, where $A_{\min}$ is a dimensional
constant for the fixed angular partition. In the wall alternative there
are the following restrictions of the two vectors in \eqref{tree:reanalysis}.

\begin{enumerate}
\item The inputs $f_{y'}^{\rm tan}$ on $\cB_{y'}$ are tangent to $Y$ at
scale $\rho$. Their energies $E_{y'}^{\rm tan}$ are at most $E$, and the
number of centers is at most $C_N(S/\rho)^N$.
\item At each center $y'$ there are finitely many translation vectors $b$,
with $|b|\le2w$, and disjoint sublists $\cB_{y',b}$ of $\cB_{y'}$.
The inputs $f_{y',b}$ are tangent to
$Z+b$ at scale $\rho$. Their energies $E_{y',b}$ satisfy
\begin{equation}\label{tree:simultaneous}
\begin{aligned}
\sum_{y'} E_{y'}&\lesssim E,\quad
\sum_b E_{y',b}\lesssim E_{y'},\\
\max_b E_{y',b}&\lesssim
K^2(S\rho)^{l\delta_m}(\rho/S)^{l/2} E_{y'} .
\end{aligned}
\end{equation}
When $l=0$ the single translate is $b=0$ and $E_{y',0}\le E_{y'}$.
\end{enumerate}

For these same choices,
\begin{equation}\label{tree:wallmass}
\begin{aligned}
\cM\le{}& C(1+\log S)^2\left(
\sum_{y'}\cM_{\Psi,A'}^{y'}(f_{y'}^{\rm tan};\cB_{y'})
+\sum_{y',b}\cM_{\Psi,A'}^{y'}(f_{y',b};\cB_{y',b})\right)\\
&+\mathop{\rm RapDec}(S) E^{p/2}.
\end{aligned}
\end{equation}
The constants may depend on $D,B_m$, the dimension, the uniform phase
and frame bounds and the fixed small exponents. They are independent of
the polynomial coefficients, $K,S,\rho,\lambda$ and the input vector.
\end{lemma}

We give the geometric part of the proof first. The estimate for a single
translate will use a transverse section of a semialgebraic set. We use the
following consequences of real algebraic geometry throughout the proof
\cite{BCR}. For sets given by a bounded number of polynomial conditions in
a bounded number of variables with bounded degrees, elimination of real
quantifiers gives a description with bounds depending only on these data.
In such a family the number of connected components of every fiber is
uniformly bounded. A semialgebraic map is $C^1$ on finitely many open pieces
up to a set of measure zero in its parameter space. In one variable the
pieces can be subdivided so that each component is monotone. The bounds
for this subdivision are uniform for a fixed description, by applying
semialgebraic decomposition with the coefficients as parameters.

\subsection{Contacts and the selection of translates}

We first prove \eqref{tree:wallmass} and the two sum estimates in
\eqref{tree:simultaneous}.
For each $y'$ the two restrictions of the old input together recover
every cap on $\cB_{y'}$ up to a rapidly decreasing error. Apply the
comparison of masses with $A'$ planes in each family and use
\eqref{tree:near}. It remains to bound the resulting masses after
reanalysis.

First we count the centers at which a fixed old packet is transverse.
We use a version of the curve and variety estimate in \cite{GHI},
for which we give the argument in the case of time graphs.
For the polynomial graph $\Gamma_*$ in \eqref{tree:curve}, consider the
times $t\in I(y,S)$ for which some $z\in Y$ satisfies
$$
|\Gamma_*(t)-z|\le a,\quad
\dist(\dot\Gamma_*(t),T_zY)\ge\alpha,\quad
a=3C_{\rm near} C_4 w,\quad \alpha=c'C_4w/(2\rho).
$$
This set contains all times witnessing failure of \eqref{tree:newwall}.
It is semialgebraic, since the orthogonal normal projection on $Y$ has
rational entries with positive denominator given by a Gram determinant.
Choose the lexicographically first point $z(t)$ in the compact nonempty
fiber. This selection is semialgebraic. The displacement
$f_*(t)=z(t)-\Gamma_*(t)$ is bounded by $a$, and each component is
monotone on a bounded number of intervals. On every smooth piece,
$\dot z(t)\in T_{z(t)}Y$, whence $|\dot f_*(t)|\ge\alpha$.
The sum of the variations of the components bounds the integral of
$|\dot f_*|$ by $C a$. Thus the time set has length $O(a/\alpha)=O(\rho)$
and consists of a bounded number of intervals and points.
The velocity is bounded. Every center counted also has a ball in its
list met by the packet, within $O(\rho)$ in time of a witnessing point.
Thus the centers lie in a bounded number of $O(\rho)$-balls.
Their separation proves $\sum_{y'}E_{y'}\lesssim E$.

For either family and any assigned sublist, keep the child coordinates
meeting that sublist and compatible with at least one old packet of
the family. They recover the output of the old family in every cap on
that sublist up to $\mathop{\rm RapDec}(S)\sqrt E$. Indeed, for a fixed
ball the contribution of the nonmeeting coordinates is estimated using
the packet tails of Lemma~\ref{lem:atoms}. This includes the infinite
position lattice, by summing the squares of those tails first and then
using $\sum_{T'}|c'_{T'}|^2\le E$. The meeting coordinates have
$|v_{T'}|\le C_0\rho$, and there are only polynomially many. For those
with no compatible old packet we use \eqref{tree:compatible} and
Lemma~\ref{lem:transfer}. These errors decay faster than any prescribed
power of $S^{-1}$ since $\rho\ge S^{3/4}$ and $K\le\rho^{2\delta_*}$.

For a retained child $T'$ and any compatible $T$ we have on $I(y',\rho)$
\begin{equation}\label{tree:path}
\begin{aligned}
|\Gamma_{T'}(t)-\Gamma_T(t)|&\lesssim S^{1/2+d}+\sqrt\rho=o(w),\\
|\dot\Gamma_{T'}(t)-\dot\Gamma_T(t)|&\lesssim
\rho^{-1/2}+w/\lambda=o(w/\rho).
\end{aligned}
\end{equation}
In fact the child meets the list and has bounded speed, so
$|\Gamma_{T'}(t)-y'|\lesssim\rho$ throughout the interval.
The change of frequency center in $D_{\Gamma_{T'}(t),y'}$ costs
$O(\rho|\xi_T-\xi_{T'}|)=O(\sqrt\rho)$. Use the identity
$D_{z,y}=D_{z,y'}+D_{y',y}$ and \eqref{tree:compatible}, then the
fixed-time inverse bound, to obtain the first line. The second follows
by differentiating the core equation, or by the space and frequency
bounds on $G$ in Proposition~\ref{prop:geo}.

For the tangential family take the full list $\cB_{y'}$ in this
construction. At a time of contact the child core is within $C_4w/10$
of $Y$. By \eqref{tree:path} and \eqref{tree:newwall}, its velocity has
distance at most $2c'C_4w/\rho$ from every tangent space at a point of
$Y$ within $C_{\rm near} C_4w$ of the child core. To extend the distance bound
from contact to the full interval, start at a nearest point at contact
and solve on $Y$ the equation
\begin{equation}\label{tree:ode}
\dot z(t)=\pi_{T_{z(t)}Y}\dot\Gamma_{T'}(t).
\end{equation}
The vector field is smooth and bounded. At any finite endpoint the curve
has a limit in the closed submanifold $Y$ and can be continued there.
As long as $|z(t)-\Gamma_{T'}(t)|\le C_4w$, the increase in the distance
in either time direction is at most $8\rho(2c'C_4w/\rho)$.
Taking $16c'<1/4$ and $2c'<c_{\rm tan}$ gives \eqref{tree:tangent}
for $Y$ at scale $\rho$ by a first exit argument. In this argument the
point $z(t)$ can have last coordinate different from $t$. The energy
bound follows from the two frame contractions, and the bound on the
number of centers follows by packing.

For the transverse family write $\cP$ for its old packets at a fixed
$y'$. If $m=N$, keep the child coordinates for $\cB_{y'}$ with $b=0$.
In the remaining case $m<N$, we first remove the balls for which
there are no two meeting packets of $\cP$ whose directions at the ball
center are separated by at least $c/K$, with $c>0$ fixed. On any such
ball the meeting windows intersect only a bounded number of the caps.
Indeed the angular parametrization is bi-Lipschitz, the old window size
is $o(K^{-1})$, and the cap centers are separated at scale $K^{-1}$.
For each such cap use one plane containing a direction of that cap.
This determines a sufficient $A_{\min}$. The other packets give
only the error estimated above. For each remaining ball we will use
two such old packets as witnesses.

Choose $0<\sigma_m<\min(\delta_m,\beta_m)/200$ and set $s_*=uS^{-\sigma_m}$.
The two thicknesses in \eqref{tree:wallscale} give
\begin{equation}\label{tree:buffers}
\begin{aligned}
&K^2+\rho^{1/2+d}=o(s_*),\quad u=o(w),\\
&\frac{\rho(w/S+\rho^{-1/2})}{s_*}
=S^{\sigma_m}\left((\rho/S)^{1/2-\delta_m}+\rho^{-\delta_m}\right)=o(1).
\end{aligned}
\end{equation}
For the last limit we used $\rho/S\le S^{-\beta_m/2}$ and $\rho\ge S^{3/4}$.

\emph{Selection of translates.}
Take a lattice of mesh $s_* /(100\sqrt N)$ inside $B(0,2w)$.
For a remaining ball center $x$ let $N_x(s)$ be the number of lattice
vectors $b$ with $\dist(x,Z+b)\le s$. A meeting packet gives
$\dist(x,Z)\le w+o(w)$, so $N_x(s_*)\ge1$.
The total number of vectors is at most $C_N(w/s_*)^N$, a fixed power
of $S$ up to a constant. For each $x$ there is a scale $s$ in the
geometric progression starting at $s_*$ with ratio $100$, $s\le u/100$,
such that
$$
N_x(100s)\le C_{\sigma_m,N}N_x(s).
$$
Otherwise the counts would grow by more than the total number of vectors
in the available $\gtrsim\sigma_m\log S$ steps. Grouping by this scale
and a dyadic range $L\le N_x(s)<2L$ retains at least a multiple of
$(1+\log S)^{-2}$ of the transverse mass for a common pair $(s,L)$.
Here the weights are the individual broad masses of the transverse old
input with $A'$ planes.

Select each lattice vector independently with probability $1/L$.
For each center in the chosen group the probability of an inner cover
at radius $s$ is at least $1-e^{-1}$. The expected number of outer
covers at radius $100s$ is at most $2C_{\sigma_m,N}$. By Markov's
inequality, the probability of an inner cover and at most
$8C_{\sigma_m,N}$ outer covers is greater than $1/4$. Taking the
weighted expectation, choose a realization retaining at least one
quarter of the mass of the group on centers with both properties.
Assign each retained ball to one of its inner covers, and use its
assigned sublist $\cB_{y',b}$ to restrict the one vector in
\eqref{tree:reanalysis} as above.

Suppose $T'$ is selected for $b$. At a contact with a ball assigned
to $b$, its core is within $2s$ of $Z+b$. If $z+b$ is within $C_{\rm near}u$
of this core at any time in $I(y',\rho)$, then $z$ is within
$C_{\rm near}u+2w+o(w)\le C_{\rm near}w$ of a compatible old core at the same time.
By \eqref{tree:tangent}, \eqref{tree:path} and \eqref{tree:buffers},
$$
\dist(\dot\Gamma_{T'}(t),T_{z+b}(Z+b))
\lesssim w/S+\rho^{-1/2}=o(s/\rho).
$$
Solve \eqref{tree:ode} with $Z+b$ in place of $Y$. Up to a first
exit at distance $4s$ the integrated velocity difference is $o(s)$.
It follows that the core stays within $3s$ of $Z+b$ on all of
$I(y',\rho)$ and satisfies the full tangency condition at scale $\rho$.
The parent and child cores themselves need only be $o(w)$ apart.

If a child coordinate occurs for several $b$, fix any retained ball
that it meets. The preceding conclusion at the center time of this
ball applies to every one of these translates. By \eqref{tree:buffers}
all of them are outer covers of its center. Hence the coordinate occurs
at most $8C_{\sigma_m,N}$ times. The analysis contraction in
\eqref{tree:reanalysis} now gives
$\sum_b E_{y',b}\le8 C_{\sigma_m,N} E_{y'}$.
The cap recovery on each assigned sublist, with the planes chosen
there for its own child input, proves \eqref{tree:wallmass}.
Only the maximum bound in \eqref{tree:simultaneous} remains.

\subsection{Sections transverse to an algebraic variety}

To prove the maximum bound, we will use a volume estimate in the parameters
of a plane. This allows the columns spanning the plane to be poorly
conditioned. For $z\in Z$ let $N_z$ be an $l$ by $N$ matrix whose rows
form an orthonormal basis of the normal space of $Z$.

\begin{lemma}\label{tree:section}
Suppose $l\ge1$, $Z_0$ is a compact semialgebraic subset of $Z$ of bounded
description, and $P'$ is a fixed $N$ by $l$ matrix satisfying
$|\det(N_zP')|\ge\Delta>0$ on $Z_0$.
For $a\in\R^N$ and $r'>0$,
$$
\left|\{s\in\R^l:\dist(a+P's,Z_0)\le r'\}\right|
\lesssim\Delta^{-1}(r')^l .
$$
The constant depends only on the dimension and the description bounds
for $Z$ and $Z_0$.
\end{lemma}

\begin{proof}
On the set in question choose $z(s)$ to be the lexicographically first
nearest point in $Z_0$. Write $f(s)=z(s)-a-P's$. The choice is
semialgebraic of uniformly bounded description. On the open pieces
where $z$ is $C^1$, which cover the domain up to a null set,
$N_{z(s)}D_s z=0$. By Cauchy--Binet,
$$
\Delta\le|\det(N_{z(s)}D_s f)|
\le\sum_{|I|=l}|\det D_s f_I|,
$$
where $f_I$ denotes the projection onto the coordinates in $I$.
On each piece the preimages of a given point with nonzero Jacobian
are isolated in the corresponding fiber. Their number is bounded
uniformly by the semialgebraic component bound. The image lies in a
ball of radius $r'$ in $\R^l$. By the area formula the integral of
each absolute Jacobian is $O((r')^l)$. One can first apply the formula
on relatively compact subsets of the pieces and then exhaust them.
Summing proves the estimate.
\end{proof}

\subsection{Concentration for a single translate}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:wall}]
Fix $y'$ and one of its translates $b$, with $l\ge1$. We estimate the
sum of squares of the selected coordinates from the function before
selection. For this purpose fix a child frequency window $\theta'$ with
center $\xi_0$. Group the child positions $v'$ by cubes $Q$ of side
$S^{1/2+d}$ in $\R^n$. For a group $\iota=(\theta',Q)$ let $\cP_\iota$
consist of all old transverse packets at $y'$ with frequency windows
intersecting $\theta'$ and
$$
\dist(v_T-D_{y',y}(\xi_T),Q)\le C S^{1/2+d}.
$$
Let $h_\iota$ be the function in \eqref{tree:reanalysis} for this group
and set $F_\iota=(\overline{\psi_{\theta'}}h_\iota)^\vee$.
Here $\psi_{\theta'}$ is the child frame window. The coefficients with
$v'\in Q$ are unchanged up to $\mathop{\rm RapDec}(S)\sqrt{E_{y'}}$
if computed from $h_\iota$. This follows from \eqref{tree:compatible}.
Each old packet enters only a bounded number of groups. Its frequency
window meets boundedly many larger child windows and its displaced
position is close to boundedly many cubes. The synthesis contraction
and Plancherel give
\begin{equation}\label{tree:group}
\sum_\iota\|F_\iota\|_2^2\lesssim E_{y'} .
\end{equation}

\emph{A common time for the position estimates.}
Consider a group with a selected position and $\cP_\iota\ne\varnothing$.
Groups with no old packet contribute only the preceding error. Take the
center $z_*$ of a ball assigned to $b$ that is met by one selected child
of the group. Write $t_*$ for its time and $v_*=D_{z_*,y'}(\xi_0)$.
All selected $v'\in Q$ are within $O(S^{1/2+d})$ of $v_*$, by contact
for one position and the size of $Q$. For every $T\in\cP_\iota$,
$$
|v_T-D_{z_*,y}(\xi_T)|
\lesssim S^{1/2+d}+\rho|\xi_T-\xi_0|
\lesssim S^{1/2+d}.
$$
Thus at time $t_*$ all these old cores and the selected child cores of
the group lie within $o(w)$ of $z_*$. The factor $\rho$ here follows
from $|z_*-y'|\lesssim\rho$. The selected child cores are also within
$u$ of $Z+b$ at $t_*$, even if their original contacts with their assigned
balls occurred at different times.

Freeze at $z_*$ and write
$$
M=(D_\xi\Sigma_{z_*}(\xi_0))^\top,\quad M_x=M|_{\R^n\times\{0\}},
\quad q_0=G_{z_*}(\xi_0),\quad Z_*=Z\cap\overline B(z_*,4w).
$$
We have $\ker M=\R q_0$ and $M_x$ is uniformly invertible. If $r_{v'}$
is the spatial displacement of the child core from $z_*$ at $t_*$,
Taylor's formula in space gives
$$
v'=v_*+M_x r_{v'}+O(w^2/\lambda).
$$
Here $w^2/\lambda\le S^{2\delta_m}=o(u)$. Since $|b|\le2w$ and
$|r_{v'}|=o(w)$, a witnessing point of $Z$ belongs to $Z_*$. It follows
that for every selected $v'$,
\begin{equation}\label{tree:positions}
|v''-v'|\le u\ \Longrightarrow\
\dist\left(z_*-b+(M_x^{-1}(v''-v_*),0),Z_*\right)\le C u .
\end{equation}

\emph{A finite set of spatial directions.}
Write $\Lambda=A_{z_*}^{-1}$ for the dual form of
Proposition~\ref{prop:geo}, $\Sigma=\Sigma_{z_*}$, $G=G_{z_*}$
and $V_z=T_zZ$. Thus $G^\top\Lambda G=0$ and $\Sigma$ is a bounded
scalar multiple of $\Lambda G$ on the patch. By \eqref{tree:tangent} and the common
time just chosen, for every $z\in Z_*$ we have
\begin{equation}\label{tree:oldangles}
\begin{aligned}
\dist(G(\xi),V_z)&\lesssim w/S
&&(\xi\text{ in any old window of }\cP_\iota),\\
\dist(q_0,V_z)&\lesssim w/S+\rho^{-1/2}.
\end{aligned}
\end{equation}
The first line uses the old window size $S^{-1/2}$ and a change of
base point of size $o(w)$, which costs $O(w/\lambda)$. For the second
line take one old window in the group intersecting the child window.
The two old witnesses at $z_*$ also satisfy the first bound, regardless
of whether they belong to $\cP_\iota$.

Let $q_1,q_2$ be the witness velocities at $z_*$. They are on the same
sheet of the null cone of $\Lambda$, and their angular separation is
at least $c/K$. Under a uniformly invertible linear change reducing
$\Lambda$ to the standard Lorentz form, write their images as
$r_i(\omega_i,1)$, $|\omega_i|=1$. We have $r_1r_2\gtrsim1$ and
$|\omega_1-\omega_2|\gtrsim K^{-1}$. Hence
$$
(q_1+q_2)^\top\Lambda(q_1+q_2)
=-r_1r_2|\omega_1-\omega_2|^2\le-c_1 K^{-2}.
$$
Projection of the sum onto $V_z$ changes this value by $O(w/S)=o(K^{-2})$.
If $U_z$ is an orthonormal column basis of $V_z$, it follows that
$U_z^\top\Lambda U_z$ has a negative eigenvalue of modulus at least
$c_2 K^{-2}$. By interlacing the other eigenvalues have a uniform
positive lower bound. For an orthonormal column basis $P_z$ of
$(\Lambda V_z)^\perp$, complementary minors give
\begin{equation}\label{tree:minor}
|\det(N_zP_z)|=
\frac{|\det(U_z^\top\Lambda U_z)|}
{\det(U_z^\top\Lambda^2U_z)^{1/2}}\gtrsim K^{-2}.
\end{equation}
Indeed, an orthonormal basis of the complementary column space is
$\Lambda U_z(U_z^\top\Lambda^2U_z)^{-1/2}$. Express the two bases in
the orthogonal frame with columns $U_z,N_z^\top$.

For a vector $p$ with last coordinate $p_t$, write
$\mathcal R p=p-p_t q_0$. This is a spatial vector since $(q_0)_t=1$,
and $M\mathcal R p=Mp$. The entries of $N_z\mathcal R P_z$ differ from
those of $N_zP_z$ by $O(w/S+\rho^{-1/2})=o(K^{-2})$.
Thus \eqref{tree:minor} still holds for the spatial columns $\mathcal R P_z$.

Consider the compact set of all these directions,
$$
\mathcal D=\{\mathcal R p:z\in Z_*,\ p\perp\Lambda V_z,\ |p|=1\}.
$$
In its linear span choose a basis $d_1,\dots,d_{r'}$ from $\mathcal D$
maximizing the volume of the parallelepiped. Every vector in $\mathcal D$
has coefficients of modulus at most one in this basis, as is seen by
replacing one basis vector at a time. Apply this to the columns of
$\mathcal R P_z$. Cauchy--Binet and the bound $l!$ on each minor of the
coefficient matrix show that for each $z$ some $l$-column submatrix
$D_I$ of the basis satisfies
\begin{equation}\label{tree:spatial}
|\det(N_zD_I)|\ge c_3 K^{-2}.
\end{equation}
The sets $Z_I$ on which \eqref{tree:spatial} holds cover $Z_*$.
They are compact semialgebraic sets of uniformly bounded description.
Indeed, the squared determinant is $\det(D_I^\top N_z^\top N_zD_I)$,
and the normal projection has a rational expression in the gradients
of the defining polynomials. The columns are fixed after the choice of
the basis. This construction permits different points of $Z_*$ to have
different tangent spaces.

\emph{Frequency support and sampling.}
Write $d_i=\mathcal R p_i$ with $p_i\perp\Lambda V_{z_i}$ for some
$z_i\in Z_*$. On the Fourier support of $F_\iota$ we have
$|p_i\cdot\Sigma(\xi)|\lesssim w/S$ by the first line of
\eqref{tree:oldangles}, since $\Sigma$ is a bounded scalar multiple of
$\Lambda G$. In the child window, homogeneity and Taylor's formula give
$\Sigma(\xi)=M^\top\xi+O(\rho^{-1})$. Identifying a spatial column
with its first $n$ coordinates, we obtain
\begin{equation}\label{tree:band}
|(M_x d_i)\cdot\xi|=|(M p_i)\cdot\xi|
\lesssim w/S+\rho^{-1}\lesssim w/S
\quad(\xi\in\supp\widehat F_\iota).
\end{equation}
Using the second line of \eqref{tree:oldangles} for the frequency
support would give an additional term of size $\rho^{-1/2}$.

For each nonempty $Z_I$ let $\Omega_I$ consist of the positions $v''$
satisfying the distance bound in \eqref{tree:positions} with $Z_*$ replaced
by $Z_I$. Use the coordinates
$$
v''=v_*+M_x(a+D_I s),\quad
a\perp\operatorname{ran}D_I,\quad a\in\R^n,\quad s\in\R^l.
$$
For fixed $a$, Lemma~\ref{tree:section} applied with columns $D_I$
bounds the measure of the allowed $s$ by $C K^2 u^l$.
By \eqref{tree:band} the function $s\mapsto F_\iota(v_*+M_x(a+D_Is))$
has Fourier support in $[-Cw/S,Cw/S]^l$. The functions here are Schwartz,
so this follows also by restricting the Fourier integral directly.
Fourier inversion and Cauchy--Schwarz bound its squared supremum by
$C(w/S)^l$ times its squared $L^2$ norm in $s$. Integrate in $a$ and
use the same constant Jacobian on both sides. We obtain
\begin{equation}\label{tree:before}
\int_{\Omega_I}|F_\iota(v'')|^2\,dv''
\lesssim K^2 (uw/S)^l\|F_\iota\|_2^2 .
\end{equation}
In these coordinates the columns of $D_I$ need no further normalization.
In particular a small singular value of $D_I$ does not change the frequency
bound. The union of the at most $\binom nl$ sets $\Omega_I$ contains
the $u$-neighborhood of the selected positions by \eqref{tree:positions}.

Let $D_{\theta'}$ denote the frequency cube used for the child Fourier
series. Up to a fixed normalization and the rapidly decreasing error,
the selected coefficient at $v'$ is
$|D_{\theta'}|^{-1/2} F_\iota(v')$. A smooth cutoff equal to one on
this cube gives a reproducing kernel at scale $\sqrt\rho$. Its $L^1$
norm is bounded, and its prefactor $\rho^{-n/2}$ cancels
$|D_{\theta'}|^{-1}\sim\rho^{n/2}$ after Cauchy--Schwarz. Thus
$$
|D_{\theta'}|^{-1}|F_\iota(v')|^2
\lesssim_H \int_{\R^n}|F_\iota(v'')|^2
(1+|v''-v'|/\sqrt\rho)^{-H}\,dv'' .
$$
On summing over the selected positions the weight is bounded uniformly
by the spacing of the lattice. Outside $\bigcup_I\Omega_I$ it is at most
$C_H(\sqrt\rho/u)^{H-n}$, which is bounded by a constant times
$(\rho/S)^{l/2}$ for $H>n+(N+2)/\delta_m$.
It follows from \eqref{tree:before} that the sum of the selected
coefficient squares in the group is at most
$$
C K^2 (uw/S)^l\|F_\iota\|_2^2+\mathop{\rm RapDec}(S) E_{y'}.
$$
There are at most polynomially many relevant groups. Sum using
\eqref{tree:group} and $uw/S=(S\rho)^{\delta_m}(\rho/S)^{1/2}$ to get
the maximum estimate in \eqref{tree:simultaneous}.
\end{proof}

We record the consequence for the sum of powers of the energies.
For every $2\le p\le4$,
\begin{equation}\label{tree:moments}
\sum_{y',b}E_{y',b}^{p/2}
\lesssim
\left[K^2(S\rho)^{l\delta_m}\right]^{p/2-1}
(\rho/S)^{l(p-2)/4} E^{p/2}.
\end{equation}
For each $y'$ use the maximum estimate to the power $p/2-1$, then the
sum estimate in \eqref{tree:simultaneous}. Finally
$\sum_{y'} E_{y'}^{p/2}\le E^{p/2-1}\sum_{y'} E_{y'}\lesssim E^{p/2}$.
For $l=0$ the factor in square brackets can be omitted.

\section{Broad estimates for packet coefficients}\label{sec:coeff}

For $k\le m\le N$ set
\begin{equation}\label{tree:exponents}
p_m=\frac{2(m+k)}{m+k-2},\quad
e(p)=\frac12-\frac{N+k}{2}\left(\frac12-\frac1p\right).
\end{equation}
These exponents arise in the induction on dimension for the cone
in \cite{Schippa}, where the upper exponent at $m=k$ is perturbed.
We prove the estimate for the coefficients themselves.
At $m=k$ the summation over cells at exponent $p_k$ has degree power
zero. To treat this endpoint we sum a finite number of successive
partitions at the same radius, keeping track of the original balls
that have not yet entered a wall neighborhood.

\begin{proposition}\label{prop:coef}
Fix $\epsilon_0>0$, $0<\epsilon\le1$, and an initial degree bound.
There are exponents $\delta_{k-1},\ldots,\delta_N,d,\delta_*>0$ as
in Section~\ref{sec:partition}, a positive integer $A_{\rm in}$ and
a constant $C_*$ with the following property.
Let $\lambda\ge S^{1+\epsilon_0}$, $1\le K\le S$, and let $\cB$ be a
list of complete $K^2$-balls as in that section. Fix a cap partition at
parameter $K$ as in Section~\ref{sec:root} for all descendant lists.
For balls extending beyond the chart, extend the output by zero.
Suppose the isotropic
packets in $f=\sum_T c_T a_T$ at center $y$ and scale $S$ satisfy
\eqref{tree:tangent} for an $m$-dimensional transverse complete
intersection of the given degree bound. Assume the initial windows are
supported in a fixed compact frequency patch with room for enlargement
inside the phase chart. Then for $2\le p\le p_m$
and $A\ge A_{\rm in}$,
\begin{equation}\label{tree:coef}
\cM_{p,A}^y(f;\cB)
\lesssim_\epsilon K^{p C_*} S^{p(e(p)+\epsilon)} E^{p/2},
\quad E=\sum_T |c_T|^2 .
\end{equation}
The parameters and the implicit constant may depend on the dimension,
$\epsilon_0,\epsilon$, the initial degree bound and the uniform chart,
frame and cutoff bounds. They are independent of $S,K,\lambda$, the
list and the coefficients of the defining polynomials.
\end{proposition}

\subsection{Choice of parameters}

Let $a_{\min}=2^{k-N}\epsilon$ and $C_N=100(N+1)^3$ for the estimates
of powers below. Choose
\begin{equation}\label{tree:deltas}
\begin{aligned}
0<\delta_{k-1}&<\min(1/100,a_{\min}/(10^4 N)),\\
0<\delta_m&<a_{\min}\delta_{m-1}/(10^5 C_N)
\quad (k\le m\le N),\\
0<d,\delta_*&<\delta_N/100 .
\end{aligned}
\end{equation}
These choices give $\delta_{m-1}\le\beta_m\le2\delta_{m-1}$
in \eqref{tree:wallscale}. Write $\beta_*=\min_{k\le m\le N}\beta_m$.
Use the index $j$ to count the transverse changes of radius, carrying it
unchanged through a drop in dimension. Set
$$
a_{m,j}=2^{m-N}\epsilon(1+\beta_*/4)^j,\quad
\zeta=\beta_* a_{\min}/64.
$$
Let $J_{\rm in}$ be the least integer with $a_{k,J_{\rm in}}\ge3N+10$.
Take
$$
A_{m,j}= A_{\min}2^{J_{\rm in}-j+m-k+1},\quad
A_{\rm in}=A_{N,0},\quad C_*>\frac{3N+10}{\delta_*}.
$$
Here $A_{\min}$ is an integer as in Lemma~\ref{lem:wall}.
A passage from $(m,j)$ to either $(m-1,j)$ or $(m,j+1)$ halves
the number of planes. All the other operations preserve this number.

We specify how the domains of the induction are chosen.
A change of radius increases $i=j+N-m$ by one, so we can take nested
compact frequency patches with positive gaps, indexed from $0$ to
$J_{\rm in}+N-k+1$, inside the larger chart of Section~\ref{sec:geo}.
At index $i$ the active windows are supported in the $i$th patch.
At a change of radius the new frame has square sum one there, and
every new window intersecting the old support lies in the next patch.
Indeed its diameter is $O(\rho^{-1/2})$, and we can increase the fixed
lower bound for partitioning after the gaps have been chosen. The
initial patch contains the supports needed for the initial coefficients.
The multiplier $\beta$ and the cap tests are kept fixed. In space the
fixed enlargement for the child chart fits into the corresponding
parent enlargement since $|y-y'|\le2S$ and $\rho\le S/10$.

Use a single partition degree $D$ for this proof. The only lower bound on
$D$ beyond Lemma~\ref{lem:cell} will be \eqref{tree:degree} below, which
depends on the three constants in \eqref{tree:cell} and on $\zeta$.
Set $B_N$ at least as large as the initial degree bound and use
$$
B_{m-1}=C_{\rm alg}\max(B_m,D).
$$
Only the tangential family keeps the new intersection. A transverse
child uses $Z+b$, with the same degrees as $Z$.
These choices and the lower bound for partitioning are uniform for
the finitely many indices of the induction.

\subsection{The estimate on a wall}

\begin{proof}[Proof of Proposition~\ref{prop:coef}]
For $k\le m\le N$ and $0\le j\le J_{\rm in}$ we prove
\begin{equation}\label{tree:state}
\cM_{p,A_{m,j}}^y(f;\cB)\le C_{m,j}
K^{p C_*} S^{p(e(p)+a_{m,j})}E^{p/2},\quad 2\le p\le p_m,
\end{equation}
for the degree and support bounds just specified.
Proceed in increasing order of $m$ and, at fixed $m$, in decreasing
order of $j$. At each pair we first prove the upper endpoint and
then the whole interval. If $S$ is bounded, $j=J_{\rm in}$ or
$K>S^{\delta_*}$, we use
$$
\|U_y(\beta m_\tau f)\|_\infty\lesssim\sqrt E,\quad
\sum_{B\in\cB}|B|\lesssim (S+K^2)^N\lesssim S^{2N}.
$$
The first bound follows from compact frequency support and synthesis.
If a ball extends outside the chart in this crude estimate, the
output there can be extended by zero. Since $pe(p)\ge-N$ in the
stated range, the choices of $J_{\rm in}$ and $C_*$ suffice.
These three cases give \eqref{tree:state} directly for all $2\le p\le p_m$.
In the rest of the proof $K^2\ll S$ and $K\le\rho^{2\delta_*}$
at every child of the current scale.

Let $p=p_m$ and consider the wall alternative of Lemma~\ref{lem:cell}.
Take $A'=A_{m,j}/2$ in Lemma~\ref{lem:wall}. If $m=k$, the tangential
family contributes only a rapidly decreasing error. To see this,
take a ball in its list met by some child packet. At its center time
choose a nearest point of $Y$ to that core. All meeting child cores
at this time are within $C_{\rm near} C_4 w$ of the same point, since their
distance to the ball center is at most $\rho^{1/2+d}=o(C_4w)$ up to
a fixed constant. By \eqref{tree:tangent} all their directions are
close to the tangent space there. Moving to the ball center and
including the child frequency windows, the distance of each unit
direction to that space is
$$
O(\rho^{-1/2+\delta_{k-1}}+\rho^{1/2+\delta_{k-1}}/\lambda)
=o(K^{-2}).
$$
The tangent space has dimension $k-1$. Every cap intersecting
one of the meeting windows is excluded by this single plane, since
\eqref{eq:broad} tests the minimum distance over the cap. The remaining
packets have rapidly decreasing tails. The same tail estimate suffices
if there is no meeting packet.

For $m>k$ we have $p_m<p_{m-1}$, so we can use the already proved
estimate \eqref{tree:state} at $(m-1,j)$ with exponent $p_m$.
Each energy $E_{y'}^{\rm tan}$ is at most $E$. After division by
$K^{pC_*} S^{p(e(p)+a_{m,j})}E^{p/2}$, the tangential sum in
\eqref{tree:wallmass} is bounded, up to a fixed constant, by
$$
(S/\rho)^{N+p|e(p)|} S^{-p a_{m,j}/2}
\le S^{\beta_m(N+p|e(p)|)-p a_{m,j}/2}
\le S^{-a_{\min}/2}.
$$
Here $a_{m-1,j}=a_{m,j}/2$, $p|e(p)|=(N-m)/(m+k-2)$ and
$\beta_m\le2\delta_{k-1}$.

For the transverse sum use $(m,j+1)$ and \eqref{tree:moments}.
After the same division its bound is a fixed constant times
$$
S^{C_N(\delta_m+\delta_*)}
(\rho/S)^{p e(p)+l(p-2)/4}
\rho^{p a_{m,j+1}}S^{-p a_{m,j}} .
$$
The transverse gain exactly cancels the change in the main power
of the radius, since
\begin{equation}\label{tree:balance}
p_m e(p_m)=-\frac{N-m}{m+k-2},\quad
\frac{l(p_m-2)}4=\frac{N-m}{m+k-2}.
\end{equation}
The saving comes from the remaining powers. In fact,
$$
a_{m,j}-(1-\beta_m/2)a_{m,j+1}
\ge (\beta_m/2-\beta_*/4)a_{m,j}
\ge \beta_m a_{m,j}/4 .
$$
By \eqref{tree:deltas}, $C_N(\delta_m+\delta_*)\le
\beta_m a_{\min}/100$. We use this inequality with the current
$\beta_m$ before taking the minimum over dimensions.
Thus the transverse ratio is $O(S^{-16\zeta})$ by
\eqref{tree:wallscale}. Including the logarithms in \eqref{tree:wallmass},
we obtain at a wall
\begin{equation}\label{tree:exit}
\cM\le C_{\rm wall}K^{p C_*}
S^{p(e(p)+a_{m,j})-8\zeta}E^{p/2}
+\mathop{\rm RapDec}(S) E^{p/2}.
\end{equation}
Here $C_{\rm wall}$ can depend on $D$, the degree bounds and the
constants for the two earlier pairs of indices.

\emph{Consecutive partitions at the same scale.}
We now apply \eqref{tree:cell} successively, ending each branch at
the first occurrence of the wall alternative. For the energy at one
partition we have
\begin{equation}\label{tree:cellpower}
\begin{aligned}
\sum_i E_i^{p/2}
&\le C_{\rm hit} C_{\max}^{p/2-1}
D^{1-(m-1)(p/2-1)} E^{p/2}
\le C_{\rm pow} E^{p/2},\\
1-(m-1)(p/2-1)&=\frac{k-m}{m+k-2}\le0 .
\end{aligned}
\end{equation}
In particular $C_{\rm pow}$ is independent of $D$, also when $m=k$.
Take $C_{\rm blk}\ge\max(2,C_{\rm mass},C_{\rm mass} C_{\rm pow})$,
uniformly over these exponents. Let $L_0=4N+16$ and choose $D$ with
\begin{equation}\label{tree:degree}
C_{\max}\le D^{1/2},\quad L_0\log_D C_{\rm blk}<\zeta .
\end{equation}
Truncate the sequence of partitions at depth
$L=\lceil L_0\log_D(2S)\rceil$.

At depth $i<L$ the sum of the bounds \eqref{tree:exit}, including the
factors from the previous applications of \eqref{tree:cell}, is at
most $C_{\rm blk}^i$ times the right hand side of \eqref{tree:exit}
with the original energy. Indeed \eqref{tree:cellpower} applies before
each summation over child lists. Since
$\sum_{i<L} C_{\rm blk}^i\lesssim S^{2\zeta}$, the sum over these
depths is admissible in \eqref{tree:state}. The factor $C_{\rm wall}$
is used only at the end of a branch. The errors of \eqref{tree:cell}
sum by the same estimate, with the decay order chosen larger than
$4N+20$ after all the local packet counts.

For a branch reaching depth $L$, its energy is at most
$D^{-L(m-1)/2}E$ by \eqref{tree:cell} and \eqref{tree:degree}.
The lists reaching this depth are disjoint as lists of the original
balls. Consequently their total volume, with multiplicity, is
$O(S^N)$ even if many different inputs occur. Using the supremum
bound on each cap, the combined contribution of these branches is
at most
$$
C C_{\rm mass}^L S^N D^{-L(m-1)p/4} E^{p/2}
\lesssim S^{\zeta+N-L_0/2} E^{p/2}.
$$
The exponent is smaller than $-N-6$. This proves \eqref{tree:state}
at $p_m$ without applying that estimate recursively at the same
indices.

\emph{Interpolation.}
We are still in the range $K\le S^{\delta_*}$, so the complete balls
in the list are contained in $B(y,2S)$.
For $2\le p<p_m$ write $1/p=(1-\theta)/2+\theta/p_m$.
On each ball choose the minimizing planes for exponent $p_m$.
Use these planes for the upper bound at $p$ and apply H\"older on
the ball to each remaining cap. Write $B_2(B)$ for the maximum of
the integrals of the squared moduli over all caps, that is,
$B_2(B)=\max_\tau\int_B |U_y(\beta m_\tau f)|^2$.
A second application of H\"older to the sum over the balls gives
$$
\cM_{p,A_{m,j}}^y(f;\cB)^{1/p}
\le \left(\sum_{B\in\cB}B_2(B)\right)^{(1-\theta)/2}
\cM_{p_m,A_{m,j}}^y(f;\cB)^{\theta/p_m}.
$$
The sum in parentheses is $O(SE)$ by bounded overlap of the balls,
\eqref{eq:fixedtime}, bounded overlap of the cap supports and synthesis.
Since $e(2)=1/2$ and $e(p)$ is affine in $1/p$, we obtain
\eqref{tree:state}, with losses $\theta a_{m,j}\le a_{m,j}$ and
$\theta C_*\le C_*$. In particular, when passing from the estimate at
$m-1$ to the exponent required at $m$, the interpolation weight of
$p_{m-1}$ is $(m+k-1)/(m+k)$. This completes the induction. Taking
$j=0$ and using $a_{m,0}\le\epsilon$ and $A_{\rm in}\ge A_{m,0}$
proves \eqref{tree:coef}.
\end{proof}

In the two dimensions used as starting points in Section~\ref{sec:finish},
\eqref{eq:expo}, \eqref{tree:exponents} and \eqref{tree:balance} give
$$
p_N=r,\quad e(r)=0,\quad
p_{N-2}=P,\quad P e(P)=-a_P .
$$
For $n=6$ we have $N-2=k$, so the latter estimate uses the endpoint
case of \eqref{tree:cellpower}.

\section{Combining the estimates and returning to the manifold}\label{sec:finish}

\subsection{Stopping at codimension two}

We now give the estimate for the first term in \eqref{high:split}. It is here
that the choice of $k$ in \eqref{eq:expo} and the hypothesis $n\ge6$ enter
together. Recall that $E_*$ and the $e(\cI)$ are squared energies.

\begin{proposition}\label{end:truncated}
For every sufficiently small $\omega>0$ there are an integer $A_{\rm out}$,
a constant $C_{\rm out}$ and admissible parameters for the packet decompositions
such that, if $W_R(f)=1$ and $K=R^\kappa$ with $\kappa$ sufficiently small,
then for each interval in the second alternative of Lemma~\ref{lem:stop},
\begin{equation}\label{end:trunc}
 \cM_{\Phi,A_{\rm out}}(g_i;\cB_i)
 \lesssim K^{C_{\rm out}} R^{A_0+\omega+C_n\eta} E_* .
\end{equation}
The constant $C_{\rm out}$ and the plane budget can be fixed before $\kappa,\eta$.
\end{proposition}

\begin{proof}
Fix $i$. Analyze the whole $g_i$ in the isotropic frame at scale $R$ and
center zero. Use the frequency margin of Section~\ref{sec:geo}. The initial
energy is at most $e(\cT_i)$. Positions outside $C_0 R$ give a rapidly
decreasing error on the list by Lemma~\ref{lem:atoms}. The coefficient
vector before this change of frame is kept for the use of \eqref{high:pruned}.
In particular, $E_*\lesssim R^n$ and every nonempty initial family gives a
polynomial lower bound for $E_*$ by \eqref{eq:active}. Empty inputs contribute
zero.

Start at $m=N$ and iterate Lemmas~\ref{lem:cell} and \ref{lem:wall} with
$\Psi=\Phi$. At a cellular step use exactly the same center, scale and frame.
At a wall use both families in Lemma~\ref{lem:wall}. Stop a branch as
soon as one of the following conditions holds.
\begin{enumerate}
\item The dimension becomes $n-1=N-2$.
\item The radius is at most $\sqrt R$.
\item The product of the degrees used at the cellular steps reaches $R^2$.
\end{enumerate}
Use the first applicable rule in this order if two conditions hold.
The degree in the product is the parameter $D$ in Lemma~\ref{lem:cell},
and we use a single value $D_{\rm out}$ throughout this construction.
The degrees of the varieties in the first rule are bounded by
$C_{\rm alg}^2\max(1,D_{\rm out})$.

We give the details on losses so the estimate applies even when there is
no strict saving in a terminal exponent. Use $\epsilon_{\rm b}>0$ in place
of $\epsilon$ in Proposition~\ref{prop:coef}. In \eqref{tree:deltas} we
can make $\max_m\beta_m$, $d$ and
$\max_m\frac{\delta_m+\delta_*}{\beta_m}$ as small as required by making
$\epsilon_{\rm b}$ small and then decreasing each successive ratio. They
will only be multiplied below by constants depending on $n$. At most
$1+2\log_{D_{\rm out}} R$ cellular steps occur on each branch. Since the
constants in \eqref{tree:cell} are independent of $D_{\rm out}$ and of
the wall degrees, choose $D_{\rm out}$ so large that the products of
the cellular constants in the mass, sum and maximum estimates, each
raised to any power at most four, together cost at most $O(R^{\omega/20})$.
One can take $D_{\rm out}$ before choosing the degrees for
Proposition~\ref{prop:coef}.

There are boundedly many changes of radius, since by \eqref{tree:wallscale}
each step reduces its logarithm by a factor at most
$1-\min_m\beta_m/2$ until the second stopping rule applies.
Write $J_{\rm out}$ for a fixed upper bound on their number.
Take $A_{\rm out}=2^{J_{\rm out}+1} A_{\rm in}$, increasing $A_{\rm in}$
to be at least $A_{\min}$ if necessary. Only a change of radius costs
a factor of two in this budget. Before each such change the radius $S$
is greater than $\sqrt R$. A terminal radius is at least
$R^{(1-\max_m\beta_m)/2}$. We can therefore require $\kappa<\delta_*/4$
and $K\le S^{\delta_*}$ throughout this construction.
The finitely many changes of frequency support use nested margins
before the first patch of the coefficient estimate.
No test ball is added at any stage.

For clarity, group the terminal nodes by the ordered sequence of
dimensions, the choices between a drop in dimension and a transverse
change, the numbers of intervening cellular steps and the stopping rule.
There are at most $O((1+\log R)^{J_{\rm out}+1})$ such groups, up to a
fixed factor. The radii in a group agree. All constants attached to
changes of radius occur boundedly often. The sum of the masses at the
leaves, with the factors in \eqref{tree:cell}, \eqref{tree:near} and
\eqref{tree:wallmass}, dominates the starting mass up to a rapidly
decreasing error. Indeed the number of vertices is polynomial in $R$,
by the bound on cellular depth and the polynomial sizes of the spatial
and translation grids. The energy of each vertex is at most $E_*$
by contraction. Since $\Phi(v)\le v^P$ and $E_*\lesssim R^n$, all errors
can be taken to sum to $O_M(R^{-M})E_*$ by increasing the finite
orders of decay. The same convention applies below.

\subsection{Three estimates on one sequence of choices}

For a fixed group write $R^{c_0},R^{c_1}$ for the cellular degree products
in dimensions $N,n$, respectively. Write $R^{-t_0},R^{-t_1}$ for the
products of $\rho/S$ at the transverse steps in the same dimensions. An
absent stage has zero exponents. Let $c=c_0+c_1$, $t=t_0+t_1$. There
are at most two steps lowering the dimension, so the terminal radius is
$S_{\rm f}=R^{1-t+O(\max\beta_m)}$. In the remaining power comparisons
write $\lesssim_{\rm b}$ for a bound allowing the product of the cellular
constants just discussed, fixed logarithmic powers and a factor
$$
 R^{C_n(\epsilon_{\rm b}+d+\max_m\beta_m+
                  \max_m\frac{\delta_m+\delta_*}{\beta_m}+\eta)}.
$$
The maxima here concern the outer stages. Only a bounded number of
these comparisons, independent of the small exponents, will be combined.

Let $E_v$ denote the energy at a leaf. By \eqref{tree:cell} and
\eqref{tree:simultaneous},
\begin{equation}\label{end:sum}
 \sum_v E_v\lesssim_{\rm b} R^c E_* .
\end{equation}
In fact a transverse step costs only a fixed factor in the sum, and
each of the at most two dimension drops costs at most
$C_N(S/\rho)^N\lesssim R^{N\max\beta_m}$.
For a single branch the factors
$K^2(S\rho)^{\delta_n}$ in \eqref{tree:simultaneous} multiply, in
dimension $n$, to at most $R^{4(\delta_n+\delta_*)/\beta_n}$,
since $\sum \log(S/\rho)\le\log R$ and
$\log(S/\rho)\ge(\beta_n/2)\log S$ there.

We next verify that at any vertex of radius $S$ the following bound holds,
including at the first drop of dimension,
\begin{equation}\label{end:prefix}
 E_{\rm vertex}\lesssim_{\rm b} R^n
 \left(\frac{\max(S,\sqrt R)}R\right)^{n/2} .
\end{equation}

Discard empty lists. Choose a point $z$ of the original cell belonging to
$I_i$ for any ball in the current list. Along the branch, $z$ lies within
a bounded multiple of each ancestor radius from the corresponding center.
Freeze all the chosen centers, coefficient restrictions and translations.
On this fixed branch the operator carrying initial coefficients to the
vertex is a product of contractions. A sequence of cellular steps is just
a restriction of coordinates in a fixed frame. For each change of frame
discard the entries in the tail of Lemma~\ref{lem:transfer}, including at
the initial change from thin packets. The error in the product is bounded
by the sum of the small operator errors times a bounded factor, since
only boundedly many changes occur. All radii here exceed $R^{1/3}$
for large $R$.

For a remaining parent--child pair of radii $S_0,S_1$,
centers $y_0,y_1$ and indices $T_0,T_1$, the frequency supports intersect.
Using \eqref{geo:cross} and \eqref{geo:der} gives
$$
\begin{aligned}
 |v_{T_0}-D_{z,y_0}(\xi_{T_0})|
 &\le |v_{T_1}-D_{z,y_1}(\xi_{T_1})|+C S_0^{1/2+d}\\
 &\quad+C S_1|\omega_{T_0}-\omega_{T_1}|\\
 &\le |v_{T_1}-D_{z,y_1}(\xi_{T_1})|+C' S_0^{1/2+d}.
\end{aligned}
$$
The same comparison works at the first conversion since $D_{z,y}$ is
homogeneous of degree zero. The last residual is $O(S)$ by the position
cutoff. Thus all original indices that can contribute lie in one set of
labels with cores at time $z_t$ within $C(S+R^{1/2+d})$ of $z$. Enlarging
the coarse ball by a fixed constant in \eqref{high:pruned} is allowed, using
the unit aperture estimate if the resulting radius exceeds $R$.

More explicitly, let $A_v$ denote the original product and $\widetilde A_v$
the product with tails removed. If $\cI_v$ denotes this set of labels,
then $\widetilde A_v\ind_{\cI_v^c}=0$. For the original vector $c$,
$$
 \|A_v c\|_2\le\|\ind_{\cI_v} c\|_2+
                  \|A_v-\widetilde A_v\|\,\|c\|_2 .
$$
The centers and restrictions stay fixed when applying $A_v$ to the
restricted input.
Lemma~\ref{lem:prune} now gives \eqref{end:prefix}. In this argument
translation changes the reference variety only. No spatial translation
is applied to the packet data.

Define
\begin{equation}\label{end:B}
 B=\max\left\{
 \frac n2 t,\quad \frac n2 t_0+(n-1)c_1+\frac12 t_1,\quad
 n c_0+(n-1)c_1+\frac12 t_1
 \right\}.
\end{equation}
We have
\begin{equation}\label{end:max}
 \max_v E_v\lesssim_{\rm b} R^{n-B}.
\end{equation}
Indeed the first term of the maximum follows from \eqref{end:prefix}
at the leaf. For the second use \eqref{end:prefix} just after the first
drop to dimension $n$, then use the maximum estimates in
\eqref{tree:cell} and \eqref{tree:simultaneous}. For the third start
with $E_*\lesssim R^n$ and multiply those maximum estimates along the
whole branch. When there is no first drop, $c_1=t_1=0$ and the
second bound is the first. A drop in dimension costs no increase in a
single energy. Omitting these steps from $t$ costs $O_n(\max_m\beta_m)$
in the exponent. All three bounds apply to the same coefficient vector.

\subsection{The terminal estimates}

For $z=P,r$ let $\gamma_z=1/a_z$. Take the convex combination of
the three entries of \eqref{end:B}, in order, with weights
$$
 1-\frac{\gamma_z}{n-1},\quad
 \frac{\gamma_z}{n(n-1)},\quad \frac{\gamma_z}{n}.
$$
They sum to one and are nonnegative since
$\gamma_P=(3n-2)/4$, $\gamma_r=(3n+2)/4$ and $n\ge6$. The
coefficients of $c_0,c_1$ both equal $\gamma_z$ and those of both
$t_0,t_1$ equal $(n-\gamma_z)/2$. Thus
\begin{equation}\label{end:convex}
 B-\gamma_z c\ge (n-\gamma_z)t/2 .
\end{equation}

If the dimension has fallen to $n-1$, then $p_{n-1}=P$ and
$P e(P)=-a_P$ in \eqref{tree:exponents}. This stopping dimension
is allowed because $n-1\ge k$. Bound $\Phi(v)$ by $v^P$ and apply
\eqref{tree:coef}. Summing over the group gives at most
$$
 C K^{PC_*} S_{\rm f}^{-a_P+P\epsilon_{\rm b}}
            (\max_v E_v)^{a_P} \sum_v E_v .
$$
After removing $E_*$ and the indicated small losses, the power of $R$
is bounded by
$$
 c+(n-B)a_P-(1-t)a_P
 =A_0-a_P(B-\gamma_P c-t)\le A_0 ,
$$
since $(n-\gamma_P)/2-1=(n-6)/8$.

If the radius has reached $\sqrt R$ before that drop, forget any remaining
tangency constraint and apply \eqref{tree:coef} with $m=N$, $p_N=r$.
Use $\Phi(v)\le R^{\ell(P-r)}v^r$. As $e(r)=0$, the corresponding power is
$$
 \ell(P-r)+c+(n-B)a_r
 =A_0-a_r\left(B-\gamma_r c-\frac1{n-2}\right).
$$
Here $t=1/2+O(\max_m\beta_m)$, and
$$
 \frac{n-\gamma_r}{4}-\frac1{n-2}
    =\frac{(n-6)(n+2)}{16(n-2)}\ge0 .
$$
The possible overshoot at the last step is within the reserved loss.

At the degree cutoff use the same ambient estimate and
$|U_y(\beta m_\tau f_v)|\lesssim E_v^{1/2}$ at each leaf. With the
optimizing planes for $r$, the $P$-th power costs at most $C E_v^{(P-r)/2}$
times the $r$-th power. The resulting exponent is $c+(n-B)a_P$.
By the last entry of \eqref{end:B},
$$
 B-\gamma_P c\ge(n-1-\gamma_P)c=(n-2)c/4\ge1
$$
since $c\ge2$. This proves the required bound at all three stops.

To sum the groups, take $\epsilon_{\rm b}$ and the costs in
$\lesssim_{\rm b}$ other than $C_n\eta$ so small that all the scale losses
just obtained together cost at most $R^{\omega/2}$. For example, first
require the product of the cellular constants with their indicated
multiplicities to cost at most $R^{\omega/20}$, then require
$\epsilon_{\rm b}$, $\max_m\beta_m$, $d$ and each ratio
$(\delta_m+\delta_*)/\beta_m$ to be below
$\omega/(10^4(N+1)^3)$. This is possible by \eqref{tree:deltas}.
Constants depending on the degree bounds of the varieties occur only at
the boundedly many changes of scale or in uniform additive errors.
All powers of logarithms, including the number of groups, are absorbed by
the remaining $R^{\omega/2}$. This proves \eqref{end:trunc}.
\end{proof}

\begin{remark}
For $n=6$, $P=5/2$, $r=12/5$, $h=8/3$, $\ell=1$. The high estimate gives
$17/12-1/6=5/4=A_0$. The codimension-two and radius comparisons require
$B-4c\ge t$ and $B-5c\ge 1/4$ at $t=1/2$, respectively.
Both inequalities can be equalities in the numerical argument. For example,
take $t_0=t_1=1/4$, $c_0=c_1=1/8$ in \eqref{end:B}.
The weights in \eqref{end:convex} for $r$ are then $0,1/6,5/6$.
This explains the use of the first drop in addition to the terminal radius.
\end{remark}

\subsection{Closing the linear induction}

\begin{proof}[Proof of Theorem~\ref{thm:ball}]
By homogeneity take $W_R(f)=1$. For the zero density case all coefficients
vanish by \eqref{eq:density} and the frame recovers $f$. We argue by induction
over dyadic ranges of $R$, uniformly over the reachable charts. The
bounded range has been verified after \eqref{eq:active}. At larger $R$
we may use \eqref{eq:inductive}.

For each $i$ apply Lemma~\ref{lem:prune} and split the active sum accordingly
on $I_i$. By \eqref{pack:short} and \eqref{high:assigned} the assigned
part costs, up to a fixed factor,
\begin{equation}\label{end:assigned}
 C_{\rm lin} R^{A_0+P\epsilon+C_n\delta_0+o(1)} J^{-P\epsilon}E_* .
\end{equation}
Use Lemma~\ref{lem:stop} for the remaining families. The passage to the selected
data in \eqref{high:selected} costs $R^{o(1)}$. If each label is used in at
most eight intervals, \eqref{pack:short} gives the same bound as
\eqref{end:assigned}.

In the other case let $X_i$ be the union of the selected cells with index $i$
and use \eqref{pack:split} with $A=A_h+A_{\rm out}$ on the corresponding
lists \eqref{high:lists}. Since $\sum_i e(\cT_i)\lesssim J E_*$, the
narrow term in \eqref{pack:narrow}, including the selection cost, is bounded by
$$
 C C_{\rm lin} R^{A_0+P\epsilon+C_n\delta_0+o(1)}
                 J K^{\zeta-2P\epsilon} E_* .
$$
For the broad term use \eqref{high:split} and
Propositions~\ref{prop:high} and \ref{end:truncated}. Each of these
acts on the same $g_i$ on the same complete balls.
For a sufficiently large fixed $C_b$, the total broad contribution is
at most
$$
 C K^{C_b} R^{A_0+\omega+C_n(\eta+\nu)+\theta+o(1)}E_* .
$$
Here we used $J\lesssim R^\eta$ and included $K^{(n-1)P}$ from
\eqref{pack:split}. The constant in this line is independent of $C_{\rm lin}$.

Choose $\omega<P\epsilon/10$ and fix the parameters and plane budgets of the
broad estimates. Choose $\kappa$ positive with
$$
 \kappa<\min(1/1000,\epsilon_0/8,\delta_*/4),\quad
 C_b\kappa<P\epsilon/10 .
$$
Take $\zeta<P\epsilon/2$, then $\eta,\nu,\theta$ positive with
$2\kappa+\eta<\epsilon_0$, $\eta<\kappa P\epsilon/4$ and
$C_n(\eta+\nu)+\theta<P\epsilon/10$.
The parameter $\delta_0$ in the density comparison can be chosen last so
that $C_n\delta_0<\min(\eta P\epsilon,\kappa P\epsilon)/4$.
All these parameters may be decreased to meet the fixed restrictions in
Sections~\ref{sec:root} and \ref{sec:high}. Fix the orders of decay after
the exponents. As $R$ increases the sum of the coefficients of $C_{\rm lin}$
after division by $R^{A_0+P\epsilon}\|f\|_2^2$ is less than $1/2$,
including the constants in the initial splitting. This uses $E_*\le\|f\|_2^2$.
The errors in discarding the inactive inputs are bounded by the same
normalizing factor times a fixed constant. Choose $C_{\rm lin}$ large
enough for the bounded range and twice the remaining constant. This
closes the induction.
\end{proof}

\subsection{The density of a modulated input}

We now return to an original phase $\varphi$ as in
Lemma~\ref{geo:mixed}. We use $\Lambda$ for a dyadic frequency or
a fixed positive multiple of one.
For the fixed initial angular change $M_0=M_{\omega,D_0}$ choose
$$
 R=(\Lambda/D_0^2)^{1/(1+\epsilon_0)} .
$$
We can assume $R$ is large. The following estimate concerns the data before
the large modulation and is the reason for taking a supremum over all
position translates in \eqref{eq:density}.

\begin{lemma}\label{app:mod}
Let $Q(\xi)$ be homogeneous of degree one, with fixed order derivatives
on an enlarged frequency patch bounded by $C_j\Lambda$ to every order
used below. Let $b$ be a fixed smooth cutoff supported in the data patch.
For $u\in L^2(\R^n)\cap L^\infty(\R^n)$ and any $\delta_1>0$,
$$
 W_R(e^{iQ} b\widehat u)^2
 \lesssim_{\delta_1} R^{n\delta_1}(1+\Lambda/R)^n\|u\|_\infty^2 .
$$
\end{lemma}

\begin{proof}
Fix a density test of aperture $s$, center $\alpha$ and position $v$.
Take $\|u\|_\infty\le1$. In the coefficient integral the phase in frequency
is $Q(\xi)+(v_T-x)\cdot\xi$. Thus the packet is centered in the original
input at $v_T+\nabla Q(\widehat\omega_T)$. Over the test the variations of the
gradient are $O(\Lambda s)$ and, after pairing with $\widehat\alpha$,
$O(\Lambda s^2)$. The second bound uses
$\widehat\alpha^\top Q''(\widehat\alpha)=0$.
If the test center is outside the enlarged chart, use a slope in the
test and a fixed enlargement of the two widths. Hence all these centers
lie inside the test box translated by the gradient at that slope and
enlarged by $C(1+\Lambda/R)$. For an aperture comparable to one the
same inclusion uses only the size of the gradient.

Enlarge that last box by a further factor $C R^{\delta_1}$ and split
$u$ inside and outside it. By the analysis bound and Plancherel, the
inside contribution to the sum of squares is at most
$$
 C R^{n\delta_1}(1+\Lambda/R)^n R^n s^{n+1}.
$$

For the other part, Taylor expansion on the fine window after removal
of the central linear modulation gives derivative bounds $O_j(\Lambda/R)$
for the remainder in the thin coordinates. The argument of Lemma~\ref{lem:atoms}
therefore bounds the coefficient kernel at displacement $w$ from its own
center by
$$
 C_M R^{-(n-1)/4}
 \left(1+\frac{|d_{\omega_T,R}(w)|}{1+\Lambda/R}\right)^{-M}.
$$
Outside the enlarged box the quotient is at least $cR^{\delta_1}$.
Indeed transverse size $\sqrt R$ and the rotation error
$O(1+s\sqrt R)$ in the short coordinate are bounded respectively by
$R s$ and $C R s^2$. The $L^1$ tail of this kernel is smaller than
every prescribed negative power of $R$ after increasing $M$, since
$1+\Lambda/R\lesssim R^{\epsilon_0}$. A single test contains only
polynomially many indices, uniformly in its position. This proves the result.
\end{proof}

\subsection{The estimate on a closed manifold}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It suffices first to prove a uniform bound for
$$
 V_\Lambda u(z)=\int e^{i\varphi(z,\eta)}
 b_\Lambda(z,\eta/\Lambda)\widehat u(\eta)\,d\eta ,
$$
where the unit-frequency amplitudes have uniformly bounded derivatives
and are supported in a fixed compact annulus and an interior output patch.
The input $u$ is
supported in a fixed compact position set. Work with the positive sign on
the finitely many charts from Lemma~\ref{geo:mixed}. Time reversal then
gives the other sign.
Choose initial conic charts in which $c_1\le\eta_n/\Lambda\le c_2$
with $c_1>0$. Let $I_0$ be an open interval on which $\beta_0=1$
and choose $c>0$ with $\beta_1=1$ on $|\omega|\le2c$.
Cover $[c_1,c_2]$ by finitely many dilates $a_j I_0$ and the slope
support by balls of radius $c/D_0$ centered at $\omega_i$. Use a smooth
partition on this product cover. On the piece indexed by $i,j$ set
$$
 \Lambda_j=a_j\Lambda,\quad M_i=M_{\omega_i,D_0},\quad
 \eta=\Lambda_j M_i\xi,\quad
 R_j=(\Lambda_j/D_0^2)^{1/(1+\epsilon_0)}.
$$
Then $\xi_n\in I_0$ and $|\xi'/\xi_n|\le c$, so $\beta=1$ throughout
the transformed support. All these subdivisions are independent of the
dyadic frequency. On a single piece write $\Lambda,M_0,R$ for
$\Lambda_j,M_i,R_j$. Subdivide the output patch as well, if necessary,
to leave the fixed margin in \eqref{geo:map}.

Expand the transformed amplitude in Fourier series in $\xi$ on a fixed
box containing $\supp\beta$ in its interior. Multiplying by $\beta$
removes all periodic copies. Integration by parts bounds the coefficients
by $C_L(1+|m|)^{-L}$ for $m\in\Z^n$ and any fixed $L$, uniformly in
the output and the frequency. Take $L>n$. The
individual frequency modulations translate the rescaled input
$$
 u_{\rm raw}(v)=u(\Lambda^{-1}M_0^{-\top}v),\quad
 \widehat u_{\rm raw}(\xi)=\Lambda^n|\det M_0|\widehat u(\Lambda M_0\xi).
$$

Suppose $|u|\le1$ on a set of volume $v_0$ and $u=0$ off that set.
The squared input norm for each term is at most $C\Lambda^n v_0$.
Cover the transformed output region by $O((\Lambda/R)^N)$ balls of
radius $R$, centered in the image of the patch. For the ball with original
base point $b'$ the initial modulation is
$Q(\xi)=\Lambda\varphi(b',M_0\xi)$. Insert a fixed smooth cutoff
equal to one on $\supp\beta$, as in Lemma~\ref{app:mod}. Thus the squared
density is bounded by $C R^{n\delta_1}(1+\Lambda/R)^n$ for every ball
and every Fourier series term. The original output volume element is
at most $C\Lambda^{-N}$ times the one in the ball coordinates.
Applying \eqref{eq:ball}, summing the balls and then using the triangle
inequality for the Fourier series in $L^P$ gives
\begin{equation}\label{app:amplitude}
\begin{aligned}
 \|V_\Lambda u\|_P^P
 &\lesssim \Lambda^{-1}(\Lambda/R)^{N+n a_P}
            R^{A_0+P\epsilon+n a_P\delta_1} v_0\\
 &\lesssim \Lambda^{A_0-1+P\epsilon+n a_P\delta_1+
                        (N+n a_P)\epsilon_0}v_0 .
\end{aligned}
\end{equation}
For general data with $\|u\|_P=1$, split the range
$\Lambda^{-B}\le |u|\le\Lambda^B$ into dyadic levels. On each one apply
\eqref{app:amplitude} after division by the upper height. Summation by
H\"older costs at most $O_B((1+\log\Lambda)^{1-1/P})$ in norm.
The two other pieces have $L^1$ norms bounded by $C\Lambda^{-B}$
and $\Lambda^{-B(P-1)}$. The bound $C\Lambda^n\|u\|_1$ suffices
there for $B$ fixed large. Since $(A_0-1)/P=b_P$, this proves
$\|V_\Lambda u\|_P\lesssim_{\epsilon'}\Lambda^{b_P+\epsilon'}\|u\|_P$
for any $\epsilon'>0$, first choosing $\epsilon_0,\epsilon,\delta_1$
sufficiently small.

At each fixed $z$, partition the frequency annulus into
$O(\Lambda^{(n-1)/2})$ caps of aperture $\Lambda^{-1/2}$.
Removing the linear part of the phase on each cap translates its kernel.
In unit cap coordinates the remaining multiplier has uniformly bounded
derivatives by the same homogeneous Taylor expansion as in
Lemma~\ref{lem:atoms}. Its inverse transform has bounded $L^1$ norm by
integration by parts. The cap dilation does not change this norm.
Thus $\|V_\Lambda\|_{\infty\to\infty}\lesssim\Lambda^{(n-1)/2}$.
For $P\le p<\infty$, interpolation with weight $P/p$ on the first bound
gives
$$
 \|V_\Lambda u\|_{L^p_{x,t}}\lesssim_{\epsilon'}
 \Lambda^{b_p+\epsilon'}\|u\|_{L^p},\quad
 b_p=\frac Pp b_P+\left(1-\frac Pp\right)\frac{n-1}2 .
$$

Finally set $s=b_p+\varepsilon$ and $u=J_g^s f$. By elliptic complex
powers \cite{Seeley} and composition of graph Fourier integral operators,
$e^{it\mathcal P_g}J_g^{-s}$ has the same local phase as the half-wave
and amplitude of order $-s$. Localize $u$ in the initial position charts
before the frequency decomposition. Each of these finitely many inputs
has $L^p$ norm at most $C\|u\|_p$ by the Jacobian bounds of the chart
maps. On a dyadic annulus, multiplication of the symbol by $\Lambda^s$
gives precisely the uniform bounds just used. With
$0<\epsilon'<\varepsilon/2$, the resulting norm series
$\sum_{\Lambda\ {\rm dyadic}}\Lambda^{-\varepsilon+\epsilon'}$ converges
over $\Lambda\ge1$. Low frequencies, the zero eigenspace and smoothing
errors are bounded by smooth kernels on compact sets. This proves
\eqref{eq:main} on smooth inputs and hence by density on $W^{s,p}(M)$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}